\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{2e0b149afbb9321ff1ca5a4f147c6200dcd59c41cbc04a034d3a15bf046e019d}
\newcommand{\revB}{1abb53eda6fdb4d056d0ece4038edd33a85a4ea5de15031a5f4d8ea254269ca1}
\newcommand{\revP}{main}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\Zm}[1]{\mathbb Z/#1\mathbb Z}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\diag}{diag}

\newcommand{\RM}[3]{\mathrm M_{#2\times #3}(#1)}
\newcommand{\Mn}[2]{\mathrm M_{#1}(#2)}
\newcommand{\I}[1]{I_{#1}}
\newcommand{\dsum}[2]{#1\oplus #2}
\newcommand{\ut}[3]{\begin{pmatrix}#1&#2\\0&#3\end{pmatrix}}
\newcommand{\cat}[2]{[\,#1\ \ #2\,]}
\newcommand{\pb}[2]{#1^{*}#2}
\newcommand{\ssum}{\mathbin{+_{\mathrm{sub}}}}

\newcommand{\sz}[1]{s_{#1}}
\newcommand{\lv}[1]{X_{#1}}
\newcommand{\dy}[2]{J_{#1,#2}}
\DeclareMathOperator{\Test}{T}

\newcommand{\Pu}[1]{\mathcal P_u(#1)}
\newcommand{\Ru}[1]{\mathcal R_u(#1)}
\newcommand{\cols}[2]{#1_{#2}}
\newcommand{\prof}[2]{h_{#1,#2}}
\newcommand{\rd}[2]{\mathrm{read}_{#1}(#2)}

\newcommand{\Hc}[2]{H(#1\mid #2)}
\newcommand{\Ic}[2]{I(#1;#2)}
\newcommand{\Cc}[3]{C(#1,#2,#3)}

\title{Regular Realizations of Sylvester Matrix Ranks and Linear Rank Inequalities}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Regular realizations of Sylvester matrix ranks and linear rank inequalities}

\hypersetup{
  pdftitle={Regular Realizations of Sylvester Matrix Ranks and Linear Rank Inequalities},
  pdfauthor={Yifeng Li},
  pdfsubject={We characterize the Sylvester matrix rank functions that admit a realization in a von Neumann regular ring. A rank r on a unital ring R admits such a realization precisely when r(p\textasciicircum 2) = r(p) for every prime integer p. Every rank on an algebra over a field admits such a realization by an algebra homomorphism, answering a question of Jaikin-Zapirain. The realizing rank can be chosen faithful, taking values in (1/d)Z for every positive integer d for which r does. We construct realizations by adjoining inner inverses over a field and by splitting a rank into parts realized over algebras over Z/pZ and over Q. We also prove that minimal ranks are regular, that faithful regular realizations factor uniquely through epic ones, and that a matrix inequality characterizes regularity. For the normalized length rank on Z/p\textasciicircum 2Z, the first failure of this inequality occurs in matrix size 2\textasciicircum(p+1)-1. Finally, we realize every nonnegative upper semicomputable real as an optimal ratio of linear rank forms on regular rank profiles and deduce undecidability at fixed arity. These results are formalised in Lean 4.},
  pdfkeywords={Sylvester matrix rank functions, von Neumann regular rings, rank condition, projective states, ring epimorphisms, linear rank inequalities, undecidability, formal verification}
}

\appto\biburlsetup{}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We characterize the Sylvester matrix rank functions that admit a realization in a von Neumann
regular ring. A rank $r$ on a unital ring $R$ admits such a realization precisely when
$r(p^2)=r(p)$ for every prime integer $p$. Every rank on an algebra over a field admits such a
realization by an algebra homomorphism, answering a question of Jaikin-Zapirain. The realizing rank
can be chosen faithful, taking values in $d^{-1}\Z$ for every positive integer $d$ for which $r$
does. We construct realizations by adjoining inner inverses over a field and by splitting a
rank into parts realized over algebras over $\Zm p$ and over $\Q$. We also prove that minimal ranks
are regular, that faithful regular realizations factor uniquely through epic ones, and that a matrix
inequality characterizes regularity. For the normalized length rank on $\Zm{p^2}$, the first
failure of this inequality occurs in matrix size $2^{p+1}-1$. Finally, we realize every
nonnegative upper semicomputable real as an optimal ratio of linear rank forms on regular rank
profiles and deduce undecidability at fixed arity. These results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


A Sylvester matrix rank function, or rank, on a ring $R$ is \emph{regular} if it is pulled back from
a rank on a von Neumann regular ring (\cref{def:rank}). If $U$ is von Neumann regular, $s$ a rank on
$U$ and $c\in\N$, then $c=cbc=c^2b$ for some $b\in U$, as $c$ is central, so $s(c)\le s(c^2)\le
s(c)$; hence every regular rank $r$ satisfies $r(c^2)=r(c)$ for $c\in\N$. For a prime $p$, the rank
$r(M)=\log\card{\im M}/(2\log p)$ on $\Zm{p^2}$ is not regular (\cref{thm:D}). For every ring, this obstruction at the primes is the only one. If $r(p^2)=r(p)$ for every prime $p$, then
$\sum_{i<k}(1-r(p_i))\le1$ for every $k$, where $p_0<p_1<\cdots$ are the primes
(\cref{prop:splitting}(e)).

Two questions of Jaikin-Zapirain are answered below. He asks whether every rank on an algebra over a
field is regular, the realization being by an algebra homomorphism \cite[\S5.6 and Question~5.7,
p.~19]{JaikinSurvey}, and raises the question again in \cite[\S5.8, pp.~21--22]{JaikinBase}. He
also asks whether two epic von Neumann regular envelopes of one rank are isomorphic over $R$, and
whether an epic envelope maps over $R$ to every other regular envelope of the rank
\cite[Question~5.11, p.~21]{JaikinSurvey}.

\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
Let $R$ be a ring and $r$ a rank on $R$.
\begin{enumerate}[label=(\alph*)]
\item $r$ is regular if and only if $r(p^2)=r(p)$ for every prime number $p$.
\item If $r$ is regular, then $r(c^2)=r(c)$ for every $c\in\N$.
\item If $r$ is regular, then $r$ has a strong realization $(U,s,f)$ (\cref{def:rank}): $U$
is von Neumann regular, $s$ is faithful, $r=\pb fs$, $f$ is injective if and only if $r$ is
faithful, $U$ is countable if $R$ is countable, and $s$ takes values in $d^{-1}\Z$ for every
integer $d>0$ for which $r$ does.
\end{enumerate}
\end{theorem}
\endgroup

\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
\begin{enumerate}[label=(\alph*)]
\item Let $k$ be a field, a type of any universe, $R$ a $k$-algebra and $r$ a rank on $R$. There are
a $k$-algebra $U$, a rank $s$ on $U$ and a $k$-algebra homomorphism $f\colon R\to U$ such that
$(U,s,f)$ is a strong realization of $r$.
\item Let $f\colon R\to U$ be a ring homomorphism, $s$ a rank on $U$ and $r=\pb fs$. Then $r$ is
regular if and only if $s$ is regular.
\end{enumerate}
\end{theorem}
\endgroup

A ring with $0=1$ carries no rank, hence by \cref{thm:C}(4) no projective state, so for such a ring
\cref{thm:A,thm:B}, \cref{thm:C}(4)--(7),
\cref{thm:D}(i) and~(ii) and \cref{cor:E}(a) and~(d) say nothing.

L\'opez-\'Alvarez obtains from every realization of a regular rank one with a faithful target rank,
by passing to the quotient by the null ideal \cite[Remark~1.4.6, p.~26]{Lopez2021}. \Cref{thm:B}(a)
answers Question~5.7 of \cite{JaikinSurvey} affirmatively. Regularity of every rank was known for
particular algebras: Jaikin-Zapirain and L\'opez-\'Alvarez show it for $K[t]/(t^n)$ over a field
$K$, for Dedekind domains containing a field and for skew Laurent polynomial rings over division
rings \cite[Proposition~2.2, p.~9, Theorem~3.5, p.~15, Corollary~5.2, p.~20, and Theorem~5.8,
p.~24]{JaikinLopez2020}, and Ara and Claramunt for the crossed products $C_K(X)\rtimes_T\Z$ by a
homeomorphism of a totally disconnected compact metric space \cite[Theorem~5.5, p.~25]{AraClaramunt}.

Jaikin-Zapirain and L\'opez-\'Alvarez state a theorem they attribute to Cohn and Malcolmson: on every
ring, the integer-valued ranks correspond bijectively to the epic division $R$-rings up to
$R$-isomorphism \cite[pp.~1--2]{JaikinLopez2020}. Crawley-Boevey's slides attribute to Schofield, as
Theorems~7.12 and~7.14 of his book, that on an algebra over a field the discrete ranks,
those with values in $\frac1n\Z$ for some $n$, correspond bijectively to equivalence classes of
homomorphisms into simple Artinian rings, and that over an arbitrary ring the same holds for the
discrete ranks under which every integer has rank $0$ or $1$ \cite[pp.~2 and 12]{CrawleyBoevey2021}.
The criterion of \cref{thm:A} requires no common denominator and imposes no zero-or-one condition on
the individual $r(p)$; integer-valued ranks are regular (\cref{cor:examples}).

Hung and Li show for a commutative ring $R$ and $a\in R$ with $a^n\notin Ra^{n+1}$ for every
$n\ge0$ that the values $r(a)$ of the ranks with $r(a^2)=0$ fill $[0,\frac12]$
\cite[Theorem~4.5, p.~15]{HungLi}, ask whether this remains true for regular ranks
\cite[Remark~4.6, p.~15]{HungLi}, and obtain on the algebra of continuous functions
$[0,1]\to\CC$ a rank with $r(f)=\frac12$ and $r(f^2)=0$ for $f(x)=x$, whose regularity they leave
open \cite[Example~5.4, p.~17]{HungLi}. Their question about regular ranks has a negative answer
already for $\Z$ and $a=2$: every regular rank $r$ on $\Z$ with $r(4)=0$ has $r(2)=0$, while the
values $r(2)$ of all ranks $r$ on $\Z$ with $r(4)=0$ fill $[0,\frac12]$ (\cref{cor:examples}). Their example on the continuous functions is regular by \cref{thm:B}(a), as is every rank on that algebra
(\cref{cor:examples}).

On an arbitrary ring, below every rank lies a regular rank, and every projective state
(\cref{def:state}) extends on idempotent matrices to a regular rank.

\begingroup\lettered{C}
\begin{theorem}\label{thm:C}
Let $R$ be a ring. In \textup{(1)--(3)}, $U$ ranges over von Neumann regular rings that are types of
$u$ and $s$ over faithful ranks on $U$.
\begin{enumerate}[label=(\arabic*)]
\item $R$ satisfies the rank condition if and only if there are $U$, $s$ and a ring homomorphism
$R\to U$.
\item If $R$ is simple and satisfies the rank condition, there are $U$, $s$ and an injective ring
homomorphism $f\colon R\to U$.
\item If $R$ is nontrivial and stably finite, there are $U$, $s$ and a ring homomorphism $R\to U$.
\item For every projective state $\chi$ on $R$ there is a regular minimal rank $s$ on $R$ with
$s(e)=\chi(e)$ for every idempotent $e\in\Mn nR$, $n\in\N$.
\item For every rank $r$ on $R$ there is a regular minimal rank $s\le r$ with $s(e)=r(e)$ for every
idempotent $e\in\Mn nR$, $n\in\N$.
\item Every minimal rank on $R$ is regular.
\item If $s\le t$ are ranks on $R$, then $s(e)=t(e)$ for every idempotent $e\in\Mn nR$, $n\in\N$.
\end{enumerate}
\end{theorem}
\endgroup

Hung and Li, who assume all rings nonzero, ask whether a ring with the rank condition, or a stably
finite ring, has a rank \cite[p.~4, and Questions~3.4 and~3.5, p.~9]{HungLi}; what Yin states on
both questions, without regularity or minimality, is reported in \cref{sec:states}.
On von Neumann regular rings Goodearl and Handelman identify pseudo-rank functions with normalized
dimension functions on finitely generated projective modules \cite[Proposition~1.1,
pp.~196--197]{GoodearlHandelman} and characterize their existence by direct finiteness of all matrix
rings over a quotient by a proper ideal \cite[Theorem~3.4, pp.~202--203]{GoodearlHandelman}, which
for simple rings becomes direct finiteness of all matrix rings over the ring \cite[Corollary~3.6,
p.~203]{GoodearlHandelman}. What \cref{thm:C} adds is that minimal ranks are regular, clause (6), so that
the regular ranks of (4) and (5) can be chosen minimal.

The criterion of \cref{thm:A} can be tested by one matrix inequality (\cref{def:test}).

\begingroup\lettered{D}
\begin{theorem}\label{thm:D}
Let $R$ be a ring and $r$ a rank on $R$.
\begin{enumerate}[label=(\roman*)]
\item $r$ is regular if and only if $r$ satisfies the matrix test in size $n$ for every $n\in\N$.
\item $r$ is regular if and only if $\Test(\lv p,\dy p0,\dy p1)$ holds for $r$, with
$\lv p,\dy p0,\dy p1\in\Mn{\sz p}R$, for every prime $p$.
\item For every prime $p$ there is a rank $t$ on $\Zm{p^2}$ with
$t(M)=\log\card{\im M}/(2\log p)$ for all $m,n\in\N$ and $M\in\RM{\Zm{p^2}}mn$, where $\im M$ is
the image of $x\mapsto Mx$ on $(\Zm{p^2})^n$; this rank is not regular, and $\sz p$ is the least
$n\in\N$ for which $t$ does not satisfy the matrix test in size $n$.
\end{enumerate}
\end{theorem}
\endgroup

No uniform finite cutoff suffices: for every $N$ there are a prime $p\ge N$ and a nonregular rank, that of
\cref{thm:D}(iii), satisfying the matrix test in every size $n\le N$ (\cref{sec:test}).

For Question~5.11 of \cite{JaikinSurvey}, ranks are compared through epimorphisms (\cref{def:epic}).

\begingroup\lettered{E}
\begin{corollary}\label{cor:E}
\begin{enumerate}[label=(\alph*)]
\item Let $r,s_1,s_2$ be ranks on rings $R,U_1,U_2$ and $f_i\colon R\to U_i$ ring
homomorphisms with $r=\pb{f_1}{s_1}$ and $r=\pb{f_2}{s_2}$. Suppose that $f_1$ is epic, $U_2$ is von
Neumann regular and $s_2$ is faithful. Then there is exactly one ring homomorphism $g\colon U_1\to
U_2$ with $g\circ f_1=f_2$, and every ring homomorphism $g$ with $g\circ f_1=f_2$ satisfies
$s_1=\pb g{s_2}$, is injective if and only if $s_1$ is faithful, and is surjective if $U_1$ is von
Neumann regular and $f_2$ is epic.
\item Let $R,U_1,U_2$ be rings with involutions $x\mapsto x^*$ (additive maps with $x^{**}=x$ and
$(xy)^*=y^*x^*$) and $f_i\colon R\to U_i$ ring homomorphisms with $f_i(x^*)=f_i(x)^*$ for $x\in R$
and $i=1,2$, $f_1$ epic. Then every ring homomorphism $g\colon U_1\to U_2$ with $g\circ f_1=f_2$
satisfies $g(y^*)=g(y)^*$ for all $y\in U_1$.
\item Let $\pi_1\colon\Q\times\Q\to\Q$ be the first projection. There are ranks $r$ on $\Q\times\Q$
and $s$ on $\Q$ with $r(M)=\rk_\Q\pi_1(M)$ and $s(N)=\rk_\Q N$ for all $m,n\in\N$,
$M\in\RM{\Q\times\Q}mn$ and $N\in\RM\Q mn$, such that $s$ is faithful, $r$ is not faithful,
$r=\pb{\pi_1}s$, $r=\pb{\mathrm{id}}r$ for the identity of $\Q\times\Q$, the rings $\Q$ and
$\Q\times\Q$ are von Neumann regular, $\pi_1$ and the identity are epic, for all $n\in\N$ and
$x_0,\dots,x_{n-1}\in\Q$ with $\sum_{i<n}x_i^2=0$ every $x_i$ is $0$, and no ring homomorphism
$g\colon\Q\to\Q\times\Q$ satisfies $g\circ\pi_1=\mathrm{id}$.
\item Let $r,s_1,s_2$ be ranks on rings $R,U_1,U_2$ and $f_i\colon R\to U_i$ epic ring homomorphisms
with $r=\pb{f_i}{s_i}$, $U_i$ von Neumann regular and $s_i$ faithful for $i=1,2$. There is exactly
one ring isomorphism $e\colon U_1\to U_2$ with $e\circ f_1=f_2$, and every such $e$ satisfies
$s_1=\pb e{s_2}$. In the situation of \textup{(b)}, every ring isomorphism $e\colon U_1\to U_2$ with
$e\circ f_1=f_2$ satisfies $e(y^*)=e(y)^*$ for all $y\in U_1$.
\end{enumerate}
\end{corollary}
\endgroup

When envelopes carry faithful ranks, as in \cite[Definition~1.4.5, p.~26]{Lopez2021} and
\cite[pp.~10--11]{JaikinLopezOneRelator}, \cref{cor:E} answers both parts of Question~5.11
affirmatively: an epic realization $(U_1,s_1,f_1)$ with $U_1$ von Neumann regular and $s_1$ faithful
maps uniquely, injectively and rank-preservingly over $R$ into every faithful regular realization of
the same rank (\cref{cor:E}(a)), and two such epic realizations are isomorphic over $R$
(\cref{cor:E}(d)). Under the unrestricted definition, in which the inducing rank need not be
faithful, both conclusions fail for the rank $r$ on $\Q\times\Q$ of \cref{cor:E}(c): the projection
$\pi_1$ and the identity are epic realizations of $r$ in von Neumann regular rings, and the identity
does not factor through $\pi_1$. The regular envelopes of the survey need not
carry a faithful rank, while its epic $*$-regular $R$-rings do, and for these uniqueness is its
Theorem~5.14; its Question~5.16 asks Question~5.11 for a $*$-regular rank \cite[pp.~19, 22--23,
Theorem~5.14 and Question~5.16]{JaikinSurvey}.

\Cref{sec:forms} turns to integer linear inequalities between ranks of sums of images. For subspaces
over fields, Chen states that the possible factors in a class of conditional rank and entropy
inequalities are exactly the positive left-c.e.\ reals and $+\infty$, attained on linear ranks over
all fields \cite[Theorem~12, pp.~23--25]{ChenUniversal}, and that validity of homogeneous integer
linear rank inequalities in a sufficiently large fixed number of subspaces is co-r.e.-complete over
every fixed field and over all fields \cite[Corollary~7, p.~22]{ChenValidity}. Idempotents over von
Neumann regular rings with faithful ranks and rectangular blocks over any ring with a regular rank
give the same profiles $\Pu N=\Ru N$, which contain the profiles of matrices over every algebra over
a field, in particular those of subspaces over fields (\cref{prop:model}). By \cref{thm:F}, every
upper semicomputable real $\alpha\ge0$ is the optimal ratio of two integer forms $A,B$ of some arity,
nonnegative on polymatroids, on both classes: $\alpha B(h)\le A(h)$ for every profile $h$, and for
every $\epsilon>0$ some profile $h$ has $B(h)>0$ and $A(h)<(\alpha+\epsilon)B(h)$, where $A,B$
can be chosen so that such $h$ exist among the profiles of matrices over every field of
characteristic zero (\cref{cor:witness});
forms of
arity $1$ exist exactly for the nonnegative rationals $\alpha$, and for these there are none of
arity $0$. By \cref{cor:G}, for one fixed arity and pair $A,B$ and on both classes, none of validity
of a form given by its coefficients, validity of $qA-pB$ in $(p,q)\in\N^2$ and validity of $qA-pB$
in $(p,q)$ with $q>0$ is decidable.

The proof of \cref{thm:A,thm:B} starts over a field $k$. The upper triangular $2\times2$ matrices
over $k$ map to $\Mn2A$ for a $k$-algebra $A$ by sending the matrix unit to $E_{12}x$, $x\in A$, and
to $\Mn2k\times\Mn2k$ by sending it to $(E_{12},0)$, which has the inner inverse $(E_{21},0)$.
Weights $r(x)$ and $1-r(x)$ make the two ranks agree on every rectangle, so a common ranked target
(\cref{prop:common-target}, built from relations in \cref{sec:amalgam}) contains an inner inverse of
the common image of $E_{12}x$ and $(E_{12},0)$. Passing to its $E_{11}$-corner gives a ranked
extension in which the image of $x$ has an inner inverse (\cref{prop:one-inverse}), and a tower gives
\cref{thm:B}(a) (\cref{sec:field}). Over an arbitrary ring the obstruction is arithmetic: the kernel
and the image of multiplication by $c\in\N$ overlap in dimension $r(c)-r(c^2)$, and when this
vanishes at every prime the rank splits into parts each of which is zero at some prime or one at
every prime, and such parts are realized over algebras over $\Zm p$ and over $\Q$; every faithful
realization of the first kind has characteristic $p$, and every faithful regular realization of the
second kind is a $\Q$-algebra (\cref{lem:pure,prop:splitting}, \cref{sec:primes}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0177}{\texttt{B0177}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0179}{\texttt{B0179}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:A,thm:B} are the result
\texttt{R0453}, \cref{cor:E}, \cref{thm:D} and \cref{thm:C} the results \texttt{R0454},
\texttt{R0455} and \texttt{R0456}, and \cref{cor:G} and \cref{thm:F} the results \texttt{R0458}
and \texttt{R0459}, and in the Lake projects
\href{https://github.com/yifen9/math/tree/\revP/papers/P0062/lean}{\texttt{papers/P0062/lean}} and
\href{https://github.com/yifen9/math/tree/\revP/papers/P0062/lean-forms}{\texttt{papers/P0062/lean-forms}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Ranks and matrix operations}\label{sec:defs}


Unless otherwise specified, rings and realizing rings belong to a fixed universe $u$. Scalar fields
and scalar semirings may belong to another universe where explicitly indicated. Pullback allows
different universes for source and target. Regularity of a rank on $R$ means realization in the
universe of $R$. Rings are associative with an identity, and ring homomorphisms preserve the
identity. The natural numbers $\N$ contain $0$, $\nset N=\{0,\dots,N-1\}$, and $a\tm b=\max(a-b,0)$
is truncated subtraction in $\N$. For $c\in\N$ we also write $c$ for the element $c\cdot1_R$ of a
ring $R$. A set is countable if it is finite or countably infinite.

\paragraph{Matrices.} For a ring $R$ and $m,n\in\N$, zero included, $\RM Rmn$ is the set of
matrices with rows indexed by $\nset m$ and columns by $\nset n$, $\Mn nR=\RM Rnn$, and $\I n$ is
the identity of $\Mn nR$. A ring homomorphism $f$ acts on matrices entrywise,
$f(A)_{ij}=f(A_{ij})$, and $(a)\in\RM R11$ is the matrix with the single entry $a\in R$. For
$A\in\RM Rmn$, $C\in\RM Rmt$ and $B\in\RM Rst$ the matrices $\dsum AB$ and $\ut ACB$ of
$\RM R{(m+s)}{(n+t)}$ are the block diagonal and upper block triangular matrices, the first block
occupying the first $m$ rows and the first $n$ columns. For $A\in\RM Rmn$ and $B\in\RM Rmk$,
$\cat AB\in\RM Rm{(n+k)}$ is the horizontal concatenation.

\begin{definition}[ranks, regular ranks and strong realizations]\label{def:rank}
A \emph{Sylvester matrix rank function}, or \emph{rank}, on a ring $R$ assigns to every
$A\in\RM Rmn$, for all $m,n\in\N$, a real number $r(A)$ such that
\begin{enumerate}[label=(R\arabic*)]
\item\label{ax:nonneg} $r(A)\ge0$, $r(0)=0$ for the zero matrix of every size, and $r(\I1)=1$;
\item\label{ax:mul} $r(AB)\le r(A)$ and $r(AB)\le r(B)$ for $A\in\RM Rlm$ and $B\in\RM Rmn$;
\item\label{ax:sum} $r(\dsum AB)=r(A)+r(B)$ for all $A\in\RM Rmn$ and $B\in\RM Rst$;
\item\label{ax:tri} $r\ut ACB\ge r(A)+r(B)$ for all $A\in\RM Rmn$, $C\in\RM Rmt$ and $B\in\RM Rst$.
\end{enumerate}
We write $r(a)=r((a))$ for $a\in R$. For ranks $s,t$ on $R$ we write $s\le t$ if $s(A)\le t(A)$ for
all $m,n\in\N$ and $A\in\RM Rmn$. A rank $s$ on $R$ is \emph{minimal} if $t\le s$ implies $s\le t$
for every rank $t$ on $R$. A rank $r$ on $R$ is \emph{faithful} if $r(A)=0$ implies $A=0$ for all
$m,n$ and $A\in\RM Rmn$. For a ring homomorphism $f\colon R\to U$, with $U$ a ring of any
universe, and a rank $s$ on $U$, we write $r=\pb fs$, and say that $f$ \emph{induces} $r$ from $s$,
if $s(f(A))=r(A)$ for all $m,n$ and $A\in\RM Rmn$. A ring $U$ is \emph{von Neumann regular} if for
every $a\in U$ there is $b\in U$ with $aba=a$. The rank $r$ is \emph{regular} if there are a von
Neumann regular ring $U$, a rank $s$ on $U$ and a ring homomorphism $f\colon R\to U$ with
$r=\pb fs$; $s$ is not required to be faithful. For $d\in\RR$, say that $d\,r$ is \emph{integral}
if $d\,r(A)\in\Z$ for every $A$. For $d>0$ this means that $r$ takes values in $d^{-1}\Z$. For a
ring $U$, a ring homomorphism $f\colon R\to U$ and a rank $s$ on $U$, the triple $(U,s,f)$ is a
\emph{strong realization} of $r$ if $U$ is von Neumann regular, $s$ is faithful, $r=\pb fs$, $f$
is injective if and only if $r$ is faithful, $U$ is countable if $R$ is countable, and for every
$d\in\N$ with $d>0$, if $d\,r$ is integral then so is $d\,s$.
\end{definition}

\paragraph{Rank condition, stable finiteness, simplicity.} A ring $R$ satisfies the \emph{rank
condition} if for all $m,n\in\N$, $F\in\RM Rnm$ and $G\in\RM Rmn$ with $GF=\I m$ we have $m\le n$.
It is \emph{stably finite} if for every $n\in\N$ and all $X,Y\in\Mn nR$, $XY=\I n$ implies
$YX=\I n$. It is \emph{nontrivial} if $0\ne1$ in $R$, and \emph{simple} if it is nontrivial and its
only two-sided ideals are $0$ and $R$.

We use the following standard facts.

\begin{lemma}\label{lem:facts}
\begin{enumerate}[label=(\roman*)]
\item Let $r$ be a rank on a ring $R$ and $A,B\in\RM Rmn$. (a) For maps $\phi\colon\nset p\to\nset m$
and $\psi\colon\nset q\to\nset n$, the matrix $A_{\phi\psi}=(A_{\phi(i)\psi(j)})_{i,j}$ satisfies
$r(A_{\phi\psi})\le r(A)$, with equality if $\phi$ and $\psi$ are bijections. (b) If
$P,P'\in\Mn mR$ and $Q,Q'\in\Mn nR$ satisfy $P'P=\I m$ and $QQ'=\I n$, then $r(PAQ)=r(A)$.
(c) $r(\I n)=n$ and $r(A)\le\min(m,n)$. (d) $r(A+B)\le r(A)+r(B)$ and $r(-A)=r(A)$. (e) $R$
satisfies the rank condition. (f) $r(A)=0$ if and only if $r(A_{ij})=0$ for all $i,j$. (g) The
relation $r(a-b)=0$ is a congruence of the ring $R$; on the quotient ring $\bar R$ there is a
faithful rank $\bar r$ with $r=\pb q{\bar r}$ for the quotient map $q\colon R\to\bar R$.
\item Let $U$ be a von Neumann regular ring.
\begin{enumerate}[label=(\alph*)]
\item For every finite set $S$ and every family $(a_i)_{i\in S}$ in $U$ there is a family
$(c_i)_{i\in S}$ in $U$ with $a_i\sum_{j\in S}c_ja_j=a_i$ for every $i\in S$. For every
$A\in\RM Umn$ there is $B\in\RM Unm$ with $ABA=A$.
\item Let $j\colon U\to W$ be an injective ring homomorphism, $S,T$ finite sets, $A_{il},b_i\in U$
for $i\in S$, $l\in T$, and $x_l\in W$ with $\sum_{l\in T}j(A_{il})x_l=j(b_i)$ for every $i\in S$.
Then there are $y_l\in U$ with $\sum_{l\in T}A_{il}y_l=b_i$ for every $i\in S$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Selections of rows and columns, single entries, the sum
$A+B=\cat{\I m}{\I m}(\dsum AB)\cat{\I n}{\I n}^{\mathsf T}$ and $\I n$ as a block diagonal sum of
copies of $\I1$ reduce (a) to (f) to the axioms; $\bar r$ is defined on lifts of entries, which by
(d) and (f) does not depend on the lifts.

(ii) (a) Start from $h=0$ and add the elements one at a time. Suppose $h=\sum_jc_ja_j$ satisfies
$a_ih=a_i$ for the elements already treated. To add $a$, put $x=a(1-h)$, choose $y$ with $xyx=x$,
and replace $h$ by $h'=h+(1-h)yx$. As $(1-h)yx=(1-h)ya-(1-h)yah$, this is again a left linear
combination of the elements; $a_i(1-h)=0$ gives $a_ih'=a_i$ for the elements already treated, and
$ah'=ah+xyx=a$. Applied to the entries of a column $X\in\RM Um1$, this gives a row $Y$ with
$XYX=X$. For $A\in\RM Umn$ start from $B=0$ and treat the columns $Ae_i$ one at a time. If
$ABAe_j=Ae_j$ for the columns already treated, put $D=\I m-AB$ and $X=DAe_i$, choose $XYX=X$, and
replace $B$ by $B'=B+(e_i-BAe_i)YD$. Then $AB'=AB+XYD$, so $AB'Ae_j=Ae_j$ for the columns already
treated, where $DAe_j=0$, and $AB'Ae_i=ABAe_i+XYX=Ae_i$. The empty family and matrices with zero
rows or columns are covered by the initial zero matrices.

(b) Number $S$ and $T$, and put $A=(A_{il})\in\RM U{\card S}{\card T}$, $b=(b_i)_{i\in S}$ and
$x=(x_l)_{l\in T}$. By (a) choose $B$ with $ABA=A$. Then
$j(A)j(B)j(b)=j(A)j(B)j(A)x=j(A)x=j(b)$, that is $j(ABb)=j(b)$, so $ABb=b$ by injectivity and
$y=Bb$ solves the system over $U$.
\end{proof}

Matrices may be indexed by finite sets (\cref{lem:facts}(i)(a)). A \emph{pp formula} $\phi$ over
$R$ in the coordinates of a finite set $\nu$ is a pair $A\in R^{\rho\times\nu}$,
$B\in R^{\rho\times\omega}$ with $\rho,\omega$ finite. For a left $R$-module $M$ that is a type of
$u$, $\phi(M)=\{x\in M^\nu:Ax+By=0\text{ for some }y\in M^\omega\}$, where
$(Cx)_i=\sum_jC_{ij}x_j$, an additive subgroup. Write $\phi\le\psi$ ($\phi$ \emph{implies}
$\psi$) if $\phi(M)\subseteq\psi(M)$ for all such $M$; $\phi,\psi$ are \emph{equivalent} if
$\phi\le\psi\le\phi$. For a rank $r$ the \emph{dimension} is $d(\phi)=\card\nu-r\cat AB+r(B)$.
Formulas are denoted by their solution sets: $\top_\nu=M^\nu$ (no rows), $\ker P$ (presented by
$P$ with no witnesses), $0_\nu=\ker\I{}$, $\phi\wedge\psi$ and $\phi\times\psi$ (rows of both,
block diagonal witnesses). For $\phi=(\cat{A_1}{A_2},B)$ in $\nu_1\sqcup\nu_2$, the \emph{zero
fibre} $\phi^0=\{x_1:(x_1,0)\in\phi\}$ is $(A_1,B)$ and the \emph{projection}
$\pi\phi=\{x_2:(x_1,x_2)\in\phi\text{ for some }x_1\}$ is $(A_2,\cat{A_1}B)$. For
$P\in R^{\nu'\times\nu}$, $P\phi$ and $\phi\cap\ker P$ are the projection and the zero fibre of the
graph $\{(x,Px):x\in\phi\}$, and $\phi+\psi=\cat{\I{}}{\I{}}(\phi\times\psi)$. For $L$ in one
coordinate, $L^n=L\times\dots\times L$ ($n$ factors); for $c\in\N$, $K_c=\ker(c)$ and $L_c=(c)\top_1$.

\begin{lemma}\label{lem:dimension}
Let $r$ be a rank on $R$ and $\phi,\psi$ pp formulas in the coordinates of $\nu$.
\begin{enumerate}[label=(\alph*)]
\item If $\phi\le\psi$, then $d(\phi)\le d(\psi)$; equivalent formulas have equal dimension.
\item $0\le d(\phi)\le\card\nu$, $d(\top_\nu)=\card\nu$, $d(0_\nu)=0$, and $d(\ker P)=\card\nu-r(P)$
for every matrix $P$ with columns indexed by $\nu$.
\item If $\nu=\nu_1\sqcup\nu_2$, then $d(\phi)=d(\phi^0)+d(\pi\phi)$; bijections of the coordinates
preserve $d$.
\item For $P\in R^{\nu'\times\nu}$, $d(\phi)=d(\phi\cap\ker P)+d(P\phi)$ and $d(P\top_\nu)=r(P)$.
For every pp formula $\chi$, $d(\phi\times\chi)=d(\phi)+d(\chi)$, and
$d(\phi+\psi)+d(\phi\wedge\psi)=d(\phi)+d(\psi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\phi=(A,B)$, $\psi=(A',B')$. In $X=R^{\nu\sqcup\omega}/N$, $N$ the left span of the rows
of $\cat AB$, the classes of the unit vectors satisfy $\phi$, hence $\psi$. Lifting the witnesses
gives matrices $C,F,D$ with $A'+B'C=DA$ and $B'F=DB$. By these identities, invertible block row
and column operations take
$Z=\bigl(\begin{smallmatrix}A&B&0\\A'&0&B'\end{smallmatrix}\bigr)$ to
$\bigl(\begin{smallmatrix}A&B&0\\0&0&B'\end{smallmatrix}\bigr)$, while permuting its columns gives an
upper block triangular matrix with diagonal blocks $B$ and $\cat{A'}{B'}$. By \cref{lem:facts}(i),
\ref{ax:sum} and \ref{ax:tri}, $r(B)+r\cat{A'}{B'}\le r(Z)=r\cat AB+r(B')$, which is the claim.
(b) follows from the presentations, \cref{lem:facts}(i)(c) and $0_\nu\le\phi\le\top_\nu$, and (c)
from a permutation of the columns of $\cat AB$. (d) Decompose by (c), in both orders of the
coordinates, the graph of $P$ on $\phi$ (zero fibres $0_{\nu'}$ and $\phi\cap\ker P$, projections
$\phi$ and $P\phi$), $\phi\times\chi$, and the formula $\{(w,s):s-w\in\phi,\ w\in\psi\}$ (zero fibres
$\phi\wedge\psi$ and $\phi$, projections $\phi+\psi$ and $\psi$).
\end{proof}

Liu and Zhang state that $n\,r(1)-r\cat CB+r(B)$ is a well defined, increasing and additive
valuation on the classes of pp formulas, with value $r(X)$ on the formula $(X\mid1)$
\cite[Definition~4.4 and Lemma~4.9, \S4]{LiuZhang}, and Yin states the dimension
$n-r\cat BC+r(C)$ of a pp formula with its additivity under products, projections and kernels and
the dimension of an image \cite[Statement, and Dimension calculus on all modules]{Yin0982}.

A formula $L$ in one coordinate is \emph{closed under scalars} if $aL(M)\subseteq L(M)$ for all
$a\in R$ and $M$; $K_c$ and $L_c$ are. For $A\in\RM Rmn$ put $r_L(A)=d(AL^n)$.

\begin{lemma}\label{lem:restriction}
Let $r$ be a rank on $R$ and $L$ a pp formula in one coordinate.
\begin{enumerate}[label=(\alph*)]
\item $d(L^n)=n\,d(L)$ and $0\le r_L(A)\le n\,d(L)$ for $A\in\RM Rmn$; $r_L(0)=0$,
$r_L(\I1)=d(L)$, $r_L(AB)\le r_L(B)$, and $r_L$ satisfies \ref{ax:sum} and \ref{ax:tri}. If $L$ is
closed under scalars, $r_L(AB)\le r_L(A)$.
\item If $L$ is closed under scalars and $d(L)>0$, then $r_L/d(L)$ is a rank on $R$.
\item For a ring homomorphism $f\colon S\to R$ and a pp formula $W=(A,B)$ over $S$,
$d(f(A),f(B))$ equals the dimension of $W$ for the rank $X\mapsto r(f(X))$ on $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Clearly $r_L(0)=d(0_m)=0$ and $r_L(\I1)=d(L)$. The image of $\ut ACB$ projects onto $BL^t$ with
zero fibre containing $AL^n$, so \cref{lem:dimension}(a),(c) give \ref{ax:tri}; for $C=0$ the image
is $AL^n\times BL^t$, giving \ref{ax:sum}. As $\I nL^n=L^n$, $d(L^n)=r_L(\I n)=n\,d(L)$, and
\cref{lem:dimension}(d) gives $r_L(A)\le d(L^n)$ and, from $ABL^n=A(BL^n)$, $r_L(AB)\le r_L(B)$;
closure under scalars gives $BL^n\le L^m$. Part (b) follows, and in (c) both sides are computed
from the same ranks.
\end{proof}

\section{Relations and a common ranked target}\label{sec:amalgam}


This section builds from a rank a ring of relations with a faithful rank (\cref{prop:inverse}) and
from it a common ranked target for two ranked rings over one base (\cref{prop:common-target}). Let
$r$ be a rank on a ring $R$ and $p,q,a\in R$ with
$p^2=p$, $ap=a=qa$ and $r(a)=r(p)=r(q)$. The pairs $(y,x)$ with $py=y$ and $ay=qx$ form no graph in
general, but their projection to $x$ and their fibre over $x=0$ have the dimensions of a graph, and
composed with $a$ they give $p$ and $q$. Such relations form a ring with a rank inducing $r$; in a
ring of arrays they invert the arrows between corners of equal rank, and a corner of the result is the common target.

A \emph{pp group} of $n$-tuples is a pp formula of \cref{sec:defs} in $n$ coordinates, denoted by
its solution sets; we write $V\subseteq V'$ for $V\le V'$, $V\cap V'$ for $V\wedge V'$,
$V\ssum V'=\{v+v':v\in V,\ v'\in V'\}$ for the sum of pp groups, $R^n$ and $S^n$
for $\top_n$ and $H^{-1}V=\{x:Hx\in V\}$, again a pp group. From \cref{lem:dimension} we use for $d=d_r$:
monotonicity, $0\le d(V)\le n$, $d(\ker H)=n-r(H)$, $d(HR^n)=r(H)$, $d(V)=d(V\cap\ker H)+d(HV)$,
$d(V)=d(V^0)+d(\pi V)$ for a coordinate projection $\pi$ with zero fibre $V^0$, and
$d(V\ssum V')+d(V\cap V')=d(V)+d(V')$.

A \emph{relation} from $n$ to $m$ is a pp group $G$ of pairs $(y,x)$, $y$ an $m$-tuple (output) and
$x$ an $n$-tuple (input), with $\operatorname{dom}G=\{x:\exists y,(y,x)\in G\}$,
$\operatorname{out}G=\{y:\exists x,(y,x)\in G\}$, $\operatorname{vert}G=\{y:(y,0)\in G\}$ and
$\operatorname{ker}G=\{x:(0,x)\in G\}$. It is \emph{admitted} if $d(\operatorname{dom}G)=n$ and
$d(\operatorname{vert}G)=0$; admitted $G,H$ are \emph{equivalent} if $d(\operatorname{dom}(G\cap
H))=n$. For relations $G,H$ from $n$ to $m$, $K$ from $m$ to $l$ and $P\in\RM Rmn$ put
\[
\begin{aligned}
G+H&=\{(y+y',x):(y,x)\in G,\ (y',x)\in H\},&-G&=\{(-y,x):(y,x)\in G\},\\
KG&=\{(z,x):\exists y,\ (z,y)\in K,\ (y,x)\in G\},&\Gamma_P&=\{(Px,x)\}.
\end{aligned}
\]
The sum $G+H$ adds outputs over a common input; it is not the sum $G\ssum H$ of pp groups. Let
$\operatorname{Hom}(n,m)$ be the set of classes of admitted relations from $n$ to $m$, formulas being
presented by matrices of natural sizes so that it is a set of the universe $u$, $E=\operatorname{Hom}(1,1)$,
and $\sigma(a)$ the class of $\Gamma_{(a)}$. For $X\in\RM Emn$ let
$\Sigma_X=\sum_{i,j}\Gamma_{e_i}X_{ij}\Gamma_{e_j^{\mathsf T}}$, $e_i$ the unit columns, and
$s(X)=d(\operatorname{out}G)$ for $G$ representing $\Sigma_X$.

\begin{proposition}\label{prop:inverse}
Let $r$ be a rank on a ring $R$.
\begin{enumerate}[label=(\alph*)]
\item The operations $+$, $-$ and composition are well defined on classes and make every
$\operatorname{Hom}(n,m)$ an abelian group with zero $\Gamma_0$, composition bilinear and associative
with identities $\Gamma_{\I n}$. Thus $E$ is a ring and $\sigma\colon R\to E$ a ring homomorphism.
Moreover $s$ is a faithful rank on $E$ with $r=\pb\sigma s$, and for every $\lambda\in\RR$, if
$\lambda r(A)\in\Z$ for every matrix $A$ over $R$, then $\lambda s(X)\in\Z$ for every matrix $X$
over $E$.
\item If $c\in R$ commutes with every element of $R$, then $\sigma(c)$ commutes with every element of
$E$.
\item If $p,q,a\in R$ satisfy $p^2=p$, $ap=a$, $qa=a$, $r(a)=r(p)$ and $r(a)=r(q)$, there is $w\in E$
with $w\,\sigma(a)=\sigma(p)$ and $\sigma(a)\,w=\sigma(q)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Relations.} An admitted $G$ has $d(G)=d(\operatorname{vert}G)+d(\operatorname{dom}G)=n$. If
$K\subseteq G$ are admitted, then $d(\operatorname{out}K)=d(\operatorname{out}G)$, as
$d(K)=d(\operatorname{ker}K)+d(\operatorname{out}K)$, likewise for $G$, and $d(K)=d(G)$. A relation
$K\subseteq G\cap H$ with $d(\operatorname{dom}K)=n$ is admitted and makes $G,H$ equivalent. If
$G\sim H\sim K$, then $X=G\cap H$ and $Y=H\cap K$ are admitted, so $d(X)=d(Y)=n$. Then
$X\ssum Y\subseteq H$, whence modularity gives $d(X\cap Y)\ge d(X)+d(Y)-d(H)=n$; as
$\operatorname{vert}(X\cap Y)\subseteq\operatorname{vert}G$, this gives
$d(\operatorname{dom}(X\cap Y))=n$, and $X\cap Y\subseteq G\cap K$. For admitted $G,H$,
$\operatorname{dom}(G+H)\supseteq\operatorname{dom}G\cap\operatorname{dom}H$, of dimension at least
$n+n-n$, and $\operatorname{vert}(G+H)\subseteq\operatorname{vert}G\ssum\operatorname{vert}H$. For $KG$,
$G'=\{(y,x)\in G:y\in\operatorname{dom}K\}$ has $d(G')\ge n+(m+n)-(m+n)$ and null vertical fibre, so
$d(\operatorname{dom}KG)\ge d(\operatorname{dom}G')=n$; and $\operatorname{vert}KG\subseteq
\operatorname{out}K_V$ for $K_V=\{(z,y)\in K:y\in V\}$, $V=\operatorname{vert}G$, where
$d(\operatorname{out}K_V)\le d(K_V)\le d(\operatorname{vert}K)+d(V)=0$. The operations are monotone,
so applied to $G\cap G'$, $H\cap H'$ they respect equivalence. In each law below both sides are
admitted, so an inclusion between them gives equality of classes. One has $KG+KH\subseteq K(G+H)$
and, for a relation $L$ from $l$ to $n$, $(G+H)L\subseteq GL+HL$, the two distributive laws. Associativity of composition follows by
eliminating the two intermediate variables in either order. The laws of addition,
$\Gamma_{\I m}G=G=G\Gamma_{\I n}$, $\Gamma_{P+Q}=\Gamma_P+\Gamma_Q$ and
$\Gamma_{PQ}=\Gamma_P\Gamma_Q$ are equalities of sets, and $-G+G$ and $\Gamma_0$ both contain the
admitted relation $\{(0,x):x\in\operatorname{dom}G\}$. By the second sentence, $\rho(G)=d(\operatorname{out}G)$ is
constant on classes; $\rho(\Gamma_P)=d(PR^n)=r(P)$; $\rho(G+H)\le\rho(G)+\rho(H)$ and
$\rho(KG)\le\rho(K)$ by inclusion of outputs; $\rho(-G)=\rho(G)$; and $\rho(KG)\le\rho(G)$ by the
estimate for $K_V$ with $V=\operatorname{out}G$. If $\rho(G)=0$, then $d(\operatorname{ker}G)=n$ and
$G\cap\Gamma_0$, with domain $\operatorname{ker}G$, makes $G$ equivalent to $\Gamma_0$.

\emph{The rank.} From $\Gamma_{e_j^{\mathsf T}}\Gamma_{e_k}=\delta_{jk}\Gamma_{\I1}$ we get
$\Sigma_{X+Y}=\Sigma_X+\Sigma_Y$, $\Sigma_{XY}=\Sigma_X\Sigma_Y$, $\Sigma_{\sigma(P)}=\Gamma_P$ and
$X_{ij}=\Gamma_{e_i^{\mathsf T}}\Sigma_X\Gamma_{e_j}$. Hence $s(\sigma(P))=r(P)$, which gives
$r=\pb\sigma s$, $s(0)=0$ and $s(\I1)=1$, and the bounds for $\rho(KG)$ give \ref{ax:mul}. For \ref{ax:tri}
let $G_A,G_C,G_B$ be admitted representatives of the blocks of $\ut ACB$; its $\Sigma$ is the class of $\{((u+v,w),(x,x')):(u,x)\in G_A,(v,x')\in G_C,(w,x')\in
G_B\}$, whose output has over $w=0$ a fibre containing $\operatorname{out}G_A$ and a projection to $w$
containing $\operatorname{out}G_B'$, where $G_B'=\{(w,x')\in G_B:x'\in\operatorname{dom}G_C\}$ is
admitted as $G'$ was, so $\rho(G_B')=\rho(G_B)$. The projection formula gives \ref{ax:tri}; for $C=0$
subadditivity and the product bounds give the reverse inequality, hence \ref{ax:sum}. As
$s(X)\ge\rho(X_{ij})$, $s$ is faithful. Each $\rho(G)$ has the form $n'-r(\cat{A'}{B'})+r(B')$ and
$\lambda=\lambda r(\I1)\in\Z$, so $\lambda s(X)\in\Z$.

(b) If $(z,x)\in G$, then $(cz,cx)\in G$, multiplying equations and witnesses by the central $c$. Hence
$\sigma(c)G\subseteq G\sigma(c)$, the pair $(cz,x)$ being reached through $cx$.

(c) Let $G=\{(y,x):(1-p)y=0,\ ay=qx\}$ and $Q=\{x:qx\in aR\}$. If $av=qx$, then $(pv,x)\in G$, so
$Q\subseteq\operatorname{dom}G$; as $qa=a$, $\ker q\subseteq Q$ and $qQ=aR$, so
$d(Q)=1-r(q)+r(a)=1$. From $pR+(1-p)R=R$ and $pR\cap(1-p)R=0$, modularity gives $r(p)+r(1-p)=1$,
so $d(\ker(1-p))=r(p)$, and $a\ker(1-p)\supseteq aR$ as $av=apv$; hence
$d(\operatorname{vert}G)=d(\ker(1-p)\cap\ker a)\le r(p)-r(a)=0$. Let $w$ be the class of $G$. Then
$\Gamma_{(p)}\subseteq G\Gamma_{(a)}$, through $ax$, and $\Gamma_{(a)}G\subseteq\Gamma_{(q)}$, so $w\sigma(a)=\sigma(p)$ and $\sigma(a)w=\sigma(q)$.
For $p=q=1$ the hypotheses of (c) reduce to $r(a)=1$, and $\sigma(a)$ is a unit of $E$; this is the
case used in the proof of \cref{lem:pure}.
\end{proof}

\begin{proposition}\label{prop:common-target}
Let $S,A_1,A_2$ be rings, $\iota_i\colon S\to A_i$ ring homomorphisms and $r_i$ a rank on $A_i$
for $i=1,2$, such that $r_1(\iota_1(X))=r_2(\iota_2(X))$ for all $m,n\in\N$ and
$X\in\RM Smn$.
\begin{enumerate}[label=(\alph*)]
\item There are a ring $W$, a faithful rank $w$ on $W$ and ring homomorphisms
$j_i\colon A_i\to W$ with $j_1\circ\iota_1=j_2\circ\iota_2$ and $r_i=\pb{j_i}w$ for $i=1,2$.
\item If moreover $\kappa$ is a commutative semiring, a type of any universe, $S,A_1,A_2$ are
$\kappa$-algebras and $\iota_i(c\cdot1_S)=c\cdot1_{A_i}$ for $c\in\kappa$, then there are
$W,w,j_1,j_2$ as in (a) with $W$ a $\kappa$-algebra and $j_1,j_2$ $\kappa$-algebra homomorphisms
such that for every $d\in\RR$, if $d\,r_1(M)\in\Z$ and $d\,r_2(N)\in\Z$ for all matrices $M$ over
$A_1$ and $N$ over $A_2$, then $d\,w(P)\in\Z$ for every matrix $P$ over $W$.
\end{enumerate}
\end{proposition}

Yin states, for an arbitrary base ring $S$ and ranks on the factors that pull back to one rank on
$S$, a greatest rank on the coproduct over $S$ pulling back to each of them, which takes values in
$d^{-1}\Z$, for a positive integer $d$, when every factor rank does \cite[Statement]{Yin0982}.

\begin{proof}[Proof of \cref{prop:common-target}]
Put $r_0=\pb{\iota_1}{r_1}$ and let $d_0,d_1,d_2$ be the dimensions for $r_0,r_1,r_2$. Let $T$ be the
ring of arrays with entries $x_i,y_i\in A_i$ and $z\in S$, multiplied by
\[
\begin{pmatrix}x_1&0&y_1\\0&x_2&y_2\\0&0&z\end{pmatrix}
\begin{pmatrix}x_1'&0&y_1'\\0&x_2'&y_2'\\0&0&z'\end{pmatrix}
=\begin{pmatrix}x_1x_1'&0&x_1y_1'+y_1\iota_1(z')\\0&x_2x_2'&x_2y_2'+y_2\iota_2(z')\\0&0&zz'\end{pmatrix}.
\]
For
$M\in\RM Tmn$ let $X_i,Y_i,Z$ be its matrices of entries; then $X_i(NM)=X_i(N)X_i(M)$,
$Z(NM)=Z(N)Z(M)$ and $Y_i(NM)=X_i(N)Y_i(M)+Y_i(N)\iota_i(Z(M))$. For a pp group $V$ over $S$, $V_i$
is the pp group over $A_i$ with coefficients mapped by $\iota_i$, so $V_i(N)=V(N)$ for $N$ regarded as
an $S$-module through $\iota_i$, and $d_1(V_1)=d_0(V)$. Call $V$ \emph{admissible} for $M$ if
$V\subseteq\ker Z$, and put $I_i^M(V)=\{X_iy+Y_iv:y\text{ arbitrary},\ v\in V_i\}$,
\[
F_M(V)=n-d_0(V)+d_1(I_1^M(V))+d_2(I_2^M(V)),\qquad t(M)=\tfrac13\inf\{F_M(V):V\text{ admissible}\}.
\]

\emph{Step 1: $t$ is a rank on $T$} (without the hypothesis on $r_1,r_2$). Each $F_M(V)\ge0$, and
$\ker Z$ is admissible. For $M=0$, $F_M(S^n)=0$. For $M=\I1$, $Z=1$ forces $d_0(V)=0$ and
$I_i^M(V)$ is everything, so $F_M(V)=3$. For $NM$: an admissible $V$ for $M$ is admissible for $NM$,
and $\iota_i(Z(M))V_i=0$ gives $I_i^{NM}(V)\subseteq X_i(N)I_i^M(V)$, so $t(NM)\le t(M)$. An
admissible $V'$ for $N$ gives the admissible $U=Z(M)^{-1}V'$ for $NM$, with
$d_0(U)=n-r_0(Z(M))+d_0(V'\cap Z(M)S^n)\ge n-m+d_0(V')$ and $I_i^{NM}(U)\subseteq I_i^N(V')$, as
$\iota_i(Z(M))U_i\subseteq V'_i$; so $t(NM)\le t(N)$. For
$M=\left(\begin{smallmatrix}M'&C'\\0&M''\end{smallmatrix}\right)$ and admissible $V$, the zero fibre
$V^0$ over the last block of coordinates and the projection $V^1$ to it are admissible for $M'$ and
$M''$, with $d_0(V)=d_0(V^0)+d_0(V^1)$; the fibre of $I_i^M(V)$ over the last rows contains
$I_i^{M'}(V^0)$ and its projection to them contains $I_i^{M''}(V^1)$, so the projection formula gives
$F_M(V)\ge F_{M'}(V^0)+F_{M''}(V^1)$, hence \ref{ax:tri}. If $C'=0$, then $V'\times V''$ is
admissible for admissible $V',V''$, $d_0$ is additive on products, and
$I_i^M(V'\times V'')\subseteq I_i^{M'}(V')\times I_i^{M''}(V'')$, so
$3t(M)\le F_{M'}(V')+F_{M''}(V'')$; both infima and \ref{ax:tri} give \ref{ax:sum}.

\emph{Step 2: values.} Let $\epsilon_i\colon A_i\to T$ and $\epsilon_0\colon S\to T$ place an element
at $x_i$ and at $z$, $e_i=\epsilon_i(1)$, $e_0=\epsilon_0(1)$, and let $a_i$ have $y_i=1$ and all other
entries $0$. For $X$ over $A_i$, $F(V)=n-d_0(V)+r_i(X)$ for all $V$, least at $V=S^n$, so
$t(\epsilon_i(X))=r_i(X)/3$; for $X$ over $S$, $F(V)=n-d_0(V)$, least at $V=\ker X$, so
$t(\epsilon_0(X))=r_0(X)/3$; and $F_{(a_i)}(V)=1-d_0(V)+d_i(V_i)=1$, since $d_2(V_2)=d_0(V)$ by the
hypothesis. So $t(a_i)=t(e_i)=t(e_0)=1/3$, and $e_ia_i=a_i=a_ie_0$, $e_0^2=e_0$ and
$\epsilon_i(\iota_i(c))a_i=a_i\epsilon_0(c)$ for $c\in S$.

\emph{Step 3: the corner.} Let $E,\sigma,s$ be as in \cref{prop:inverse} for $(T,t)$. Part (c) with
$p=e_0$, $q=e_i$, $a=a_i$ gives $w_i$ with $w_i\sigma(a_i)=\sigma(e_0)$ and
$\sigma(a_i)w_i=\sigma(e_i)$. Let $W=\sigma(e_0)E\sigma(e_0)$, a ring with identity $\sigma(e_0)$,
and $f_i=\sigma(e_0)w_i\sigma(e_i)$, so $f_i\sigma(a_i)=\sigma(e_0)$ and $\sigma(a_i)f_i=\sigma(e_i)$.
Then $j_i(x)=f_i\sigma(\epsilon_i(x))\sigma(a_i)$ is a ring homomorphism $A_i\to W$, since $j_i(1)=f_i\sigma(a_i)$ and
$j_i(x)j_i(x')=f_i\sigma(\epsilon_i(x)e_i\epsilon_i(x'))\sigma(a_i)$, and
$j_i(\iota_i(c))=f_i\sigma(a_i)\sigma(\epsilon_0(c))=\sigma(\epsilon_0(c))$, so
$j_1\circ\iota_1=j_2\circ\iota_2$. Put $w(X)=s(X)/s(\sigma(e_0))$ for matrices $X$ over $W$, where
$s(\sigma(e_0))=t(e_0)=1/3$. Matrices over $W$ are matrices over $E$ with the same products and
block sums, and the identity of $\Mn1W$ is $\sigma(e_0)$, so $w$ satisfies the axioms of a rank
because $s$ does, and it is faithful as $s$ is. For $X$ over $A_i$,
$j_i(X)=\diag(f_i)\,\sigma(\epsilon_i(X))\diag(\sigma(a_i))$ and
$\sigma(\epsilon_i(X))=\diag(\sigma(a_i))\,j_i(X)\diag(f_i)$, so by \ref{ax:mul}
$s(j_i(X))=t(\epsilon_i(X))=r_i(X)/3$ and $w(j_i(X))=r_i(X)$. This proves (a).

\emph{Step 4: scalars and denominators.} For $c\in\kappa$ the array $z_c$ with
$x_1=c\cdot1$, $x_2=c\cdot1$, $z=c\cdot1$ and $y_i=0$ is central in $T$ because
$\iota_i(c\cdot1_S)=c\cdot1_{A_i}$, so $\sigma(z_c)$ is central in $E$ by \cref{prop:inverse}(b). Hence
$c\mapsto\sigma(\epsilon_0(c\cdot1_S))=\sigma(z_c)\sigma(e_0)$ makes $W$ a $\kappa$-algebra, and
$j_i(c\cdot1_{A_i})=j_i(\iota_i(c\cdot1_S))=\sigma(\epsilon_0(c\cdot1_S))$, so the $j_i$ are
$\kappa$-algebra homomorphisms. If $d\,r_1$ and $d\,r_2$ take integer values, so do $d\,r_0$ and,
by the definition of the dimension in \cref{sec:defs}, $d$ times every value of $d_0,d_1,d_2$ and $F_M$; as $\{x\in\RR:dx\in\Z\}$ is
closed and contains the nonempty set bounded below whose infimum is $3t(M)$, $3d\,t(M)\in\Z$. By
\cref{prop:inverse}(a) with $\lambda=3d$, $3d\,s(X)\in\Z$, so $d\,w(X)=3d\,s(X)\in\Z$ for every matrix
$X$ over $W$.
\end{proof}

\section{Adjoining an inner inverse}\label{sec:field}


This section proves the algebra clause of \cref{thm:B}. Let $k$ be a field, $A$ a ranked
$k$-algebra and $x\in A$. Let $T$ be the $k$-algebra of triples $(d_1,d_2,e)\in k^3$ with
$(d_1,d_2,e)(d_1',d_2',e')=(d_1d_1',d_2d_2',d_1e'+ed_2')$ and scalars $c\mapsto(c,c,0)$, the
upper triangular matrices. It maps into $\Mn2A$ and into $\Mn2k\times\Mn2k$ by
\[
\tau_x(d_1,d_2,e)=\begin{pmatrix}d_1&ex\\0&d_2\end{pmatrix},\qquad
\pi(d_1,d_2,e)=\left(\begin{pmatrix}d_1&e\\0&d_2\end{pmatrix},
\begin{pmatrix}d_1&0\\0&d_2\end{pmatrix}\right),
\]
the first a ring homomorphism because $x$ commutes with scalars. The matrix unit $e_0=(0,0,1)$ goes
to $E_{12}x$ and to $(E_{12},0)$, and the latter has the inner inverse $(E_{21},0)$. If ranks on the
two targets agree on $T$, \cref{prop:common-target} identifies the two images of $e_0$ in one ranked
ring. The agreement rests on the following formula.

\begin{lemma}\label{lem:interpolation}
Let $k$ be a field, a type of any universe, let $\iota,\kappa,\iota',\kappa'$ be finite sets, and let
$D_1\in k^{\iota\times\kappa}$, $E\in k^{\iota\times\kappa'}$ and $D_2\in k^{\iota'\times\kappa'}$.
There is $g\in\N$ such that for every $k$-algebra $A'$, every rank $t$ on $A'$ and every $y\in A'$,
with scalar matrices read in $A'$,
\[
t\ut{D_1}{E\,(y\I{\kappa'})}{D_2}=\rk_kD_1+\rk_kD_2+g\,t(y).
\]
\end{lemma}

\begin{proof}
We write $y$ for $y\I{}$ of the appropriate size. A matrix $D\in k^{\iota\times\kappa}$ of rank $j$
factors as $D=FC$ with $F'F=\I j$ and $CC'=\I j$ over $k$. Hence $t(D)=t(\I j)=j$ by the product
bounds in both directions, $DGD=D$ for $G=C'F'$, and, since $C(y\I\kappa)=(y\I j)C$,
$t(D(y\I\kappa))=t(y\I j)=j\,t(y)$ by \ref{ax:sum}. Choose $D_iG_iD_i=D_i$, put $P_1=D_1G_1$,
$P_2=G_2D_2$, $Y=(\I\iota-P_1)E$ and $g=\rk_k\bigl((\I\iota-P_1)E(\I{\kappa'}-P_2)\bigr)$. Right
multiplication by the shear $\ut{\I\kappa}{-G_1Ey}{\I{\kappa'}}$ turns $\ut{D_1}{Ey}{D_2}$ into
$\ut{D_1}{Yy}{D_2}$, and left multiplication by $\ut{\I\iota}{-YyG_2}{\I{\iota'}}$ turns this into
$\ut{D_1}{Y(\I{\kappa'}-P_2)y}{D_2}$, using $yP_2=P_2y$. The shears are invertible, so $t$ is
unchanged by \cref{lem:facts}(i)(b). This matrix is $N_1+N_2$ with $N_1=\dsum{D_1}{D_2}$ and
$N_2=\ut0{Y(\I{\kappa'}-P_2)y}0$. For $P=\dsum{P_1}{\I{\iota'}}$ and $Q=\dsum{\I\kappa}{P_2}$ we have
$PN_1=N_1$, $N_1Q=N_1$, $PN_2=0$ and $N_2Q=0$, because $P_1D_1=D_1$, $D_2P_2=D_2$, $P_1Y=0$ and
$P_2^2=P_2$. Then
\[
\begin{pmatrix}P\\\I{}-P\end{pmatrix}(N_1+N_2)\,\cat Q{\I{}-Q}=\dsum{N_1}{N_2},\qquad
N_1+N_2=\cat{\I{}}{\I{}}(\dsum{N_1}{N_2})\begin{pmatrix}\I{}\\\I{}\end{pmatrix},
\]
so $t(N_1+N_2)=t(N_1)+t(N_2)$ by \ref{ax:mul} and \ref{ax:sum}. After reordering rows and
columns (\cref{lem:facts}(i)(a)), $N_2$ is $Y(\I{\kappa'}-P_2)y$ bordered by zeros, so \ref{ax:sum}
and the factorization above give $t(N_1)=\rk_kD_1+\rk_kD_2$ and $t(N_2)=g\,t(y)$.
\end{proof}

\begin{proposition}\label{prop:one-inverse}
Let $k$ be a field, $A$ a $k$-algebra, $r$ a rank on $A$ and $x\in A$. There are a $k$-algebra $B$,
a rank $s$ on $B$ and a $k$-algebra homomorphism $\varphi\colon A\to B$ with $r=\pb\varphi s$
such that some $b\in B$ satisfies $\varphi(x)\,b\,\varphi(x)=\varphi(x)$ and, for every
$d\in\RR$, if $d\,r(M)\in\Z$ for every matrix $M$ over $A$, then $d\,s(N)\in\Z$ for every matrix
$N$ over $B$.
\end{proposition}

\begin{proof}
\emph{Three ranks.} For $X\in\RM{\Mn2A}mn$ let $X^\flat\in\RM A{2m}{2n}$ have the entry
$(X_{ij})_{ab}$ at row $(i,a)$ and column $(j,b)$, and put $r_2(X)=r(X^\flat)/2$. Flattening
commutes with products and turns $\dsum XY$, $\ut XZY$ into block matrices up to reordering, so
$r_2$ is a rank by \cref{lem:facts}(i)(a). The ordinary rank $\rk_k$ is a rank on $k$: by rank and nullity, the
kernel of $\ut ACB$ projects into $\ker B$ with fibre $\ker A$, with equality of dimensions when
$C=0$. A combination $cs_1+(1-c)s_2$ of ranks with $0\le c\le1$ is a rank, all axioms being linear
equalities and inequalities.

\emph{Agreement on $T$.} Let
$\rho=r(x)\,(\rk_k)_2\circ\mathrm{pr}_1+(1-r(x))\,(\rk_k)_2\circ\mathrm{pr}_2$ on
$\Mn2k\times\Mn2k$; here $0\le r(x)\le1$ by \cref{lem:facts}(i)(c). For $M\in\RM Tmn$ with
entrywise components $M_1,M_2,M_e$, after one reordering of rows and columns
\[
\tau_x(M)^\flat=\ut{M_1}{M_ex}{M_2},\qquad\mathrm{pr}_1\pi(M)^\flat=\ut{M_1}{M_e}{M_2},\qquad
\mathrm{pr}_2\pi(M)^\flat=\dsum{M_1}{M_2}.
\]
\Cref{lem:interpolation}, applied with one $g$ to $(A,r,x)$ and to $(k,\rk_k,1)$, gives, with
$\delta=\rk_kM_1+\rk_kM_2$,
$r_2(\tau_x M)=(\delta+g\,r(x))/2=r(x)(\delta+g)/2+(1-r(x))\delta/2=\rho(\pi M)$.

\emph{The common target.} \Cref{prop:common-target}(b) for $\tau_x,\pi$, which respect scalars, gives $W,w,j_1,j_2$. If $d\,r$ is integral, so are $2d\,r_2$ and
$2d\rho$, the latter because $d\,r(x)$ and $d(1-r(x))=d\,r(\I1)-d\,r(x)$ are integers; hence
$2d\,w$ is integral. Let $e=j_1(E_{11})$, idempotent, and $B=eWe$, a ring with unit $e$ and
a $k$-algebra by $c\mapsto c\,e$. With $E_{11}a\in\Mn2A$ the matrix with the single nonzero entry $a$ at $(1,1)$, applied entrywise
to matrices, the map $\varphi(a)=j_1(E_{11}a)$ is a $k$-algebra homomorphism
$A\to B$. Since $(E_{11}X)^\flat$ is $X\oplus0$ up to reordering, $w(j_1(E_{11}X))=r_2(E_{11}X)=r(X)/2$,
in particular $w(e)=1/2$. The inclusion $B\subseteq W$ preserves sums and products, so
$s(N)=w(N)/w(e)=2w(N)$ is a rank on $B$ with $s(\varphi(X))=r(X)$, and $d\,s=2d\,w$ is integral.

\emph{The inner inverse.} Put $v_1=j_1(E_{12})$, $v_2=j_1(E_{21})$, $z=j_1(E_{12}x)$,
$X_1=\varphi(x)$ and $Y_0=j_2(E_{21},0)$. Then $z=j_1(\tau_x(e_0))=j_2(\pi(e_0))$, so
$zY_0z=j_2\bigl((E_{12},0)(E_{21},0)(E_{12},0)\bigr)=z$. Moreover $z=X_1v_1$, $v_1v_2=e$ and
$X_1e=X_1=eX_1$. Hence $b=v_1Y_0e$ lies in $B$, because $ev_1=v_1$, and
\[
X_1bX_1=X_1v_1Y_0eX_1=zY_0X_1v_1v_2=zY_0zv_2=zv_2=X_1v_1v_2=X_1e=X_1.\qedhere
\]
\end{proof}

Crawley-Boevey's slides describe, for ring homomorphisms $R_0\to A_1$ and $R_0\to A_2$ with compatible
ranks such that two of the rings $R_0,A_1,A_2$ are simple Artinian, a compatible rank on the
coproduct $A_1*_{R_0}A_2$, attribute it to
Schofield's book and to Theorem~3.5 of Westreich~\cite{Westreich1991}, and outline it through a rank
on the triangular ring with diagonal $A_1$, $A_2$ and corner $A_1\otimes_{R_0}A_2$
\cite[p.~11]{CrawleyBoevey2021}.

The pullback clause of \cref{thm:B} is proved in \cref{sec:primes}.

\begin{proof}[Proof of the algebra clause of \cref{thm:B}]
\emph{Finite lists.} Until the last step $k$ is a type of $u$, as in \cref{prop:one-inverse}; the
independent universe of \cref{thm:B} enters only at the last step, through the image of the scalar
embedding. Applying \cref{prop:one-inverse} along a finite list $l$ in $A$, and pushing earlier
inner inverses forward, gives $\varphi\colon A\to E$ inducing $r$ from a rank $s$, keeping every
real denominator, with $\varphi(a)b\varphi(a)=\varphi(a)$ solvable for every $a$ in $l$.

\emph{Limits.} For an ultrafilter $\mathcal W$ on a set $I$ and ranks $s_i$ on rings $E_i$, the
function $X\mapsto\lim_{\mathcal W}s_i(X_i)$ on matrices over $\prod_iE_i$ is a rank: the limit
exists in $[0,n]$ for $X$ with $n$ columns, and the axioms, equalities and non-strict inequalities,
pass to it. A matrix whose coordinates vanish on a set of $\mathcal W$ has rank $0$, and a real
denominator of all $s_i$ is one of the limit, $\{y\in\RR:dy\in\Z\}$ being closed.

\emph{All old elements.} For each finite $F\subseteq A$ take $(E_F,s_F,\varphi_F)$ for a list of
$F$, and rank $P=\prod_FE_F$ by the limit $s_P$ along an ultrafilter $\mathcal U$ on the finite
subsets containing every set $\{F:F\supseteq F_0\}$. Then $r=\pb\Phi{s_P}$ for
$\Phi=(\varphi_F)_F$. For $a\in A$ let $b_F$ be an inner inverse of $\varphi_F(a)$ if $a\in F$ and
$b_F=0$ otherwise; then $\Phi(a)b\Phi(a)-\Phi(a)$ vanishes on the set $\{F:a\in F\}\in\mathcal U$,
so has rank $0$, and in the quotient of \cref{lem:facts}(i)(g) the class of $b$ is an inner inverse
of that of $\Phi(a)$. This gives $t_0\colon A\to A_1$ with every image regular, keeping every real
denominator.

\emph{The tower.} Iterating gives $t_n\colon A_n\to A_{n+1}$, $A_0=A$. Let
$C\subseteq\prod_nA_n$ be the $k$-subalgebra of sequences with $x_{n+1}=t_n(x_n)$ for all $n$
beyond some $N$, ranked by the limit $s_C$ of the coordinate ranks along an ultrafilter
$\mathcal V$ on $\N$ containing every tail; $A$ maps into $C$ by its whole trajectory, inducing
$r$. Every element of $C$ becomes regular modulo the null ideal. Indeed, if $x$ is compatible from
index $N$ onwards and $b'$ is an inner inverse of $t_N(x_N)=x_{N+1}$, the sequence $y$ with
$y_n=0$ for $n\le N$, $y_{N+1}=b'$ and $y_{n+1}=t_n(y_n)$ for $n>N$ lies in $C$, and
$x_ny_nx_n=x_n$ for all $n>N$ by induction, so $s_C(xyx-x)=0$. The quotient $U$ of $C$ by
\cref{lem:facts}(i)(g) is von Neumann regular with a faithful rank $s$ inducing $r$ along a
$k$-algebra map $g$, and keeps every denominator of $r$.

\emph{Universe and countability.} For $k$ of a universe $v$, $A\ne0$ because
$r(1)=1\ne0=r(0)$, so $k\to A$ is injective; its image $k'$ is a central subfield of $A$ in $u$,
and the construction over $k'$ gives $g\colon A\to U$ with $g(k')$ central in $U$. For $\beta\colon U\to U$ with
$y\beta(y)y=y$, the values $V$ of terms in $g(A)$ built by $-,+,\cdot,\beta$ form a von Neumann
regular subring, countable if $A$ is, and a $k$-algebra through the central elements
$g(c\cdot1_A)$; $g$ corestricts to a $k$-algebra homomorphism $f\colon A\to V$. The restriction
$s_V$ of $s$ is faithful, $r=\pb f{s_V}$, and $s_V$ keeps every denominator $d\in\N$, $d>0$, of $r$.
If $f$ is injective and $r(M)=0$ then $s_V(f(M))=0$, so $f(M)=0$ and $M=0$; if $r$ is
faithful and $f(a)=f(a')$, then $r((a-a'))=s_V(0)=0$ and $a=a'$.
\end{proof}

\section{The prime-square criterion}\label{sec:primes}


For $c\in\N$, a rank $r$ measures the overlap of the kernel and the image of multiplication by $c$
by $r(c)-r(c^2)$ (\cref{prop:splitting}(a)). This section proves \cref{thm:A}, by which regular
ranks are those with no overlap at any prime, the last assertion of \cref{thm:B}, and the
applications in \cref{cor:examples}.

\begin{lemma}\label{lem:closure}
Let $R$ be a ring.
\begin{enumerate}[label=(\alph*)]
\item If $r$ and $s$ are regular ranks on $R$ and $0\le c\le1$, then $cr+(1-c)s$ is a regular rank.
\item If $s_i$, $i\in\N$, are regular ranks on $R$, $r$ is a rank on $R$ and $\mathcal U$ is an
ultrafilter on $\N$ with $\lim_{\mathcal U}s_i(A)=r(A)$ for all matrices $A$, then $r$ is regular.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $r=\pb ft$ and $s=\pb g{t'}$ with $t,t'$ ranks on von Neumann regular rings $U,U'$, use the
rank $c\,t\circ\pi_1+(1-c)\,t'\circ\pi_2$ on the von Neumann regular ring $U\times U'$ and the map
$(f,g)$; a combination of ranks with coefficients $c,1-c\ge0$ is a rank, all axioms being linear
equalities and inequalities. (b) For $s_i=\pb{f_i}{t_i}$, use the product of the targets $U_i$,
von Neumann regular coordinatewise, with the rank $X\mapsto\lim_{\mathcal U}t_i(X_i)$ and the map
$(f_i)_i$; the limit exists in $[0,n]$ for $X$ with $n$ columns, and the axioms pass to it.
\end{proof}

\begin{lemma}\label{lem:pure}
Let $r$ be a rank on $R$.
\begin{enumerate}[label=(\alph*)]
\item If $r$ is regular, then $r(c^2)=r(c)$ for every $c\in\N$.
\item If $r(p)=0$ for some prime $p$, or $r(p)=1$ for every prime $p$, then there are a von Neumann
regular ring $U$, a type of $u$, a rank $s$ on $U$ and $f\colon R\to U$ with $r=\pb fs$ such that
$d\,s$ is integral for every real $d$ with $d\,r$ integral. In particular $r$ is regular.
\item Let $U$ be a ring of any universe, $s$ a faithful rank on $U$ and $f\colon R\to U$ a ring homomorphism with
$r=\pb fs$. If $r(p)=0$ for a prime $p$, then $U$ has characteristic $p$. If $U$ is von Neumann
regular and $r(p)=1$ for every prime $p$, then every prime is a unit in $U$ and $U$ is a
$\Q$-algebra.
\item If $R$ is an algebra over a field that is a type of the lowest universe, such as $\Zm p$ or
$\Q$, there are a von Neumann regular ring $U$, a type of $u$, a rank $s$ on $U$ and $f\colon R\to U$
with $r=\pb fs$ such that $d\,s$ is integral for every real $d$ with $d\,r$ integral.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $r=\pb ft$ with $t$ a rank on a von Neumann regular ring, there $cbc=c$ for some $b$, and $c$
is central, so $r(c)=t(bc^2)\le r(c^2)\le r(c)$ by \ref{ax:mul}. (b) If $r(p)=0$, then $p=0$ in the
quotient $\bar R$ of \cref{lem:facts}(i)(g), a $\Zm p$-algebra on which $\bar r$ takes the values of
$r$. If $r(p)=1=r(1)$ for all primes, then for every prime $p$, \cref{prop:inverse}(c), with $p$
for $a$ and both idempotents $1$, gives an inverse of $\sigma(p)$ in the ring $E$ of
\cref{prop:inverse}, and $\sigma(p)$ is central in $E$ by \cref{prop:inverse}(b); the inverse of a
central unit is central, so every positive integer is a central unit of $E$ and $E$ is a
$\Q$-algebra. Apply (d) to $\bar r$, respectively to the rank on $E$,
which keeps integrality by \cref{prop:inverse}(a), and compose.
(c) Here $s(c)=r(c)$ for $c\in\N$. If $r(p)=0$, then $p=0$ in $U$ by faithfulness, and $U$ is
nonzero as it carries a rank, so its characteristic is $p$. If $r(p)=1$, choose $b$ with $pbp=p$;
then $e=pb=bp$ is idempotent with $s(e)\ge s(pbp)=1$. With $P=\bigl(\begin{smallmatrix}e&1-e\\1-e&e
\end{smallmatrix}\bigr)$, $P^2=\I2$ and $P(\dsum10)P=\dsum e{(1-e)}$, so $s(e)+s(1-e)=1$ by
\ref{ax:sum} and \cref{lem:facts}(i)(b); hence $s(1-e)=0$ and $e=1$ by faithfulness. So every prime, hence every positive integer, is a unit,
and $U$ is a $\Q$-algebra.
(d) Run the proof of the algebra clause of \cref{thm:B} in \cref{sec:field} over the image of the
field in $R$, which lies in the universe of $R$, up to its step on universe and countability; every
step keeps every real denominator.
\end{proof}

Let $p_0<p_1<\cdots$ be the primes, $P_k=p_0\cdots p_{k-1}$ ($P_0=1$) and $w_k=d(L_{P_k})$. For
$w\ge0$, a function $F$ from all matrices over $R$ to $\RR$ is a \emph{regular multiple of weight
$w$} if $F=ws$ for a rank $s$ on $R$ that is regular if $w>0$, and a \emph{discrete multiple of
weight $w$} if $F(A)=w\,t(f(A))$ for all $A$, for a ring $U$, a type of $u$, von Neumann regular if
$w>0$, a rank $t$ on $U$ and $f\colon R\to U$, such that $dw\,t$ is integral whenever $d\,r$ is.

\begin{proposition}\label{prop:splitting}
Let $r$ be a rank on $R$.
\begin{enumerate}[label=(\alph*)]
\item For $c\in\N$, $d(L_c)=r(c)$ and $d(K_c\wedge L_c)=r(c)-r(c^2)$.
\item If $r(p^2)=r(p)$ for every prime $p$, then $r=\sum_{i<k}r_{K_{p_i}}+r_{L_{P_k}}$ on every
matrix, for every $k\in\N$.
\item For every $k$, $0\le w_k\le1$, and $r_{L_{P_k}}=w_ks_k$ on every matrix for a rank $s_k$ on
$R$ such that, if $w_k>0$, $s_k(p)=1$ for every $p\in\N$ dividing $P_k$ with $r(p^2)=r(p)$.
\item For every prime $p$, $r_{K_p}$ is a regular multiple and a discrete multiple of weight
$d(K_p)$.
\item If $r(p^2)=r(p)$ for every prime $p$, then $\sum_{i<k}(1-r(p_i))\le1$ for every $k\in\N$, and
for every matrix $M$ the sequence $k\mapsto r_{L_{P_k}}(M)$ is nonincreasing and converges to some
$L$, the series $\sum_{i\in\N}r_{K_{p_i}}(M)$ converges, and $r(M)=\sum_{i\in\N}r_{K_{p_i}}(M)+L$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $d(L_c)=d((c)\top_1)=r(c)$ by \cref{lem:dimension}(d), which applied to multiplication by $c$ on
$L_c$, with kernel $K_c\wedge L_c$ and image equivalent to $L_{c^2}$, also gives
$r(c)=d(K_c\wedge L_c)+r(c^2)$.

(b) For $k=0$, $L_1$ is equivalent to $\top_1$ and $r_{L_1}=r$ by \cref{lem:dimension}(d). For the
step put $p=p_k$, $L=L_{P_k}$, $K=K_p$ and $I=L_{pP_k}$; we show $r_L=r_K+r_I$. Choosing
$u,v\in\Z$ with $up+vP_k=1$, $px=0$ implies $x=P_k(vx)$, so $K\le L$; also $I\le L$ and $I\le L_p$.
Multiplication by $p$ on $L$ has kernel equivalent to $K$ and image equivalent to $I$, so
$d(L)=d(K)+d(I)$, and $d(K\wedge I)\le d(K_p\wedge L_p)=0$ by (a). Let $M\in\RM Rmn$. By closure
under scalars $MK^n\wedge MI^n\le(K\wedge I)^m$, of dimension $0$, and $MK^n+MI^n\le ML^n$; so
$r_K(M)+r_I(M)\le r_L(M)$ by \cref{lem:dimension}(d). Conversely $K+I\le L$ and
$d(K+I)=d(K)+d(I)=d(L)$ by \cref{lem:dimension}(d), so $(K+I)^n\le L^n$ have equal dimension (\cref{lem:restriction}(a)); since the kernel term of
\cref{lem:dimension}(d) for $M$ is monotone, $r_L(M)\le d(M(K+I)^n)\le d(MK^n+MI^n)\le
r_K(M)+r_I(M)$.

(c) $w_k=r(P_k)\in[0,1]$ by (a) and \cref{lem:facts}(i)(c). If $w_k=0$, then $r_{L_{P_k}}=0$ by
\cref{lem:restriction}(a), and $s_k=r$. Otherwise put $L=L_{P_k}$ and $s_k=r_L/w_k$. If $p\mid P_k$
and $r(p^2)=r(p)$, then $L\le L_p$, so $L\cap\ker(p)\le K_p\wedge L_p$ has dimension $0$ by (a),
and \cref{lem:dimension}(d) gives $r_L((p))=d(pL)=d(L)=w_k$.

(d) If $d(K_p)=0$, then $r_{K_p}=0$, and $r$, with $U=R$, witnesses both claims. Otherwise
$s=r_{K_p}/d(K_p)$ is a rank with $s(p)=d(pK_p)/d(K_p)=0$, so \cref{lem:pure}(b) applies to $s$.
If $\lambda r$ is integral, so is $\lambda=\lambda r(\I1)$ and hence $\lambda$ times every dimension, so
$\lambda d(K_p)\,s=\lambda r_{K_p}$ is integral, and so is $\lambda d(K_p)\,t$ for the target rank $t$ of
\cref{lem:pure}(b).

(e) At $\I1$, (b) gives $\sum_{i<k}d(K_{p_i})+w_k=1$, where $w_k\ge0$ and $d(K_p)=1-d(L_p)=1-r(p)$
by \cref{lem:dimension}(d) for multiplication by $p$ on $\top_1$ and (a). By (b) at $k$ and $k+1$,
$r_{L_{P_k}}(M)-r_{L_{P_{k+1}}}(M)=r_{K_{p_k}}(M)\ge0$, so the nonnegative sequence
$r_{L_{P_k}}(M)$ is nonincreasing with a limit $L$, and the partial sums $r(M)-r_{L_{P_k}}(M)$ of
the series converge to $r(M)-L$.
\end{proof}

The remainder $r_{L_{P_k}}$ moves with $k$; the proof of regularity replaces it by a fixed regular
limit, and the proof that integrality is kept stops at a least weight.

\begin{proof}[Proof of \cref{thm:A}]
If $r$ is regular, $r(c^2)=r(c)$ for all $c\in\N$ by \cref{lem:pure}(a). Conversely let
$r(p^2)=r(p)$ for all primes $p$, with $s_k$ as in \cref{prop:splitting}(c). Regular multiples of
weights $a,b$ add to one of weight $a+b$ (keep the other rank if $a$ or $b$ is $0$, and otherwise
use $(as+bs')/(a+b)$ and \cref{lem:closure}(a)), and $\sum_{i<k}d(K_{p_i})+w_k=1$ by
\cref{prop:splitting}(b) at $\I1$. So by \cref{prop:splitting}(b),(d), $r-r_{L_{P_k}}+w_ks$ is
regular for every $k$ and every rank $s$ that is regular if $w_k>0$. If some $w_k=0$, then
$r_{L_{P_k}}=0$, and $s=r$ shows that $r$ is regular.
Otherwise let $\mathcal U$ be an ultrafilter on $\N$ containing all sets $\{k:k\ge k_0\}$, and
$v(A)=\lim_{\mathcal U}s_k(A)$, a rank on $R$, as the axioms pass to limits of values in $[0,n]$. For $p=p_i$ and $k>i$, $s_k(p)=1$; so $v$ is $1$ at every prime and regular by
\cref{lem:pure}(b). The ranks $t_k=r-w_ks_k+w_kv$ are regular, and $\lim_{\mathcal U}t_k=r$ since
$w_k\in[0,1]$ has a limit along $\mathcal U$; apply \cref{lem:closure}(b).

Now let $r$ be regular. We find a von Neumann regular ring $V$, a rank $t$ on $V$ and $g\colon R\to
V$ with $r=\pb gt$ such that $d\,t$ is integral whenever $d\,r$ is, $d$ real. If $d\,r$ is integral
for no $d>0$, any witness of regularity will do, as then only $d=0$ remains. Otherwise fix such $d$;
every $d\,w_k$ is a natural number, so some $w_k$ is least; we show that $r_{L_{P_k}}$ is a discrete
multiple of weight $w_k$. If $w_k=0$, the remainder is zero and the identity map of $R$, with rank
$r$, witnesses the assertion. Suppose henceforth that $w_k>0$, and let $p=p_l$. Then
$i=\max(k,l+1)$ has $L_{P_i}\le L_{P_k}$, so
$w_i=w_k$, and, as $r(p^2)=r(p)$, $w_i=r_{L_{P_i}}((p))\le r_{L_{P_k}}((p))\le w_k$ by \cref{prop:splitting}(c),
\cref{lem:dimension}(a) and \cref{lem:restriction}(a). Thus $r_{L_{P_k}}/w_k$ is $1$ at all primes,
and \cref{lem:pure}(b) applies as in \cref{prop:splitting}(d). Discrete multiples of positive
weights $a,b$ add, with the rank $(a\,t\circ\pi_1+b\,t'\circ\pi_2)/(a+b)$ on $U\times U'$, and
summands of weight $0$ are dropped; so by
\cref{prop:splitting}(b),(d), $r$ is a discrete multiple of weight $1$, which gives $(V,t,g)$.

The quotient of $V$ by \cref{lem:facts}(i)(g) for $t$ is von Neumann regular with a faithful rank
inducing $r$ and keeping every real denominator; the subring of values of terms in the image of $R$,
built as in the last step of the proof of the algebra clause of \cref{thm:B}, with the same two
injectivity arguments, is a strong realization $(U,s,f)$ of $r$.
\end{proof}

\begin{proof}[Proof of the last assertion of \cref{thm:B}]
If $r=\pb fs$, then $r(c)=s(c)$ and $r(c^2)=s(c^2)$ for $c\in\N$, and \cref{thm:A} on $R$ and on
$U$ applies.
\end{proof}

The exponent $2$ in \cref{thm:A}(a) may be any integer $a\ge2$: a rank $r$ on a ring $R$ is regular if
and only if $r(p^a)=r(p)$ for every prime $p$. Indeed $r(p^{n+1})\le r(p^n)$ by \ref{ax:mul}; if
$r$ is regular, \cref{thm:A}(b) at $c=p^{2^j}$ gives $r(p^{2^j})=r(p)$ for every $j$, hence
$r(p^a)=r(p)$; conversely $r(p)\ge r(p^2)\ge r(p^a)=r(p)$, and \cref{thm:A}(a) applies.

Let $\iota\colon\Z\to R$ be the ring homomorphism; on $\Z$, a type of the lowest universe,
regularity refers to rings $U$ of that universe.

\begin{corollary}\label{cor:examples}
\begin{enumerate}[label=(\alph*)]
\item For every $t\in\RR$ there is a rank $r$ on $\Z$ with $r(4)=0$ and $r(2)=t$ if and only if
$0\le t\le\frac12$. Every regular rank $r$ on $\Z$ with $r(4)=0$ satisfies $r(2)=0$, and
\[
\{r(2):r\text{ a regular rank on }\Z\text{ with }r(4)=0\}=\{0\}.
\]
\item Every rank on the ring of continuous functions $[0,1]\to\CC$ is regular.
\item A rank $r$ on a ring $R$ is regular if and only if the rank $A\mapsto r(\iota(A))$ on $\Z$ is
regular.
\item If $r$ is a rank on a ring $R$ and $r(A)\in\Z$ for all matrices $A$, then $r$ is regular.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $r$ be a rank on $\Z$ with $r(4)=0$. Then $r(2)\ge0$, and for $A=\ut{(2)}{(1)}{(2)}$,
\ref{ax:tri} gives $2r(2)\le r(A)$; as $A=P(\dsum14)Q$ with
$P=\bigl(\begin{smallmatrix}-1&-1\\-2&-1\end{smallmatrix}\bigr)$ and
$Q=\bigl(\begin{smallmatrix}2&-1\\-1&0\end{smallmatrix}\bigr)$ invertible over $\Z$,
$r(A)=1+r(4)=1$ by \cref{lem:facts}(i)(b) and \ref{ax:sum}, so $r(2)\le\frac12$. Conversely the
pullbacks to $\Z$ of the rank of \cref{thm:D}(iii) for $p=2$ and of $\rk_{\Zm2}$ vanish at $4$ and
take the values $\frac12$ and $0$ at $2$, and the combination with coefficients $2t$ and $1-2t$ is
a rank, all axioms being linear. If $r$ is regular, then by \cref{thm:A}(b), $r(2)=r(2^2)=r(4)=0$. For the reduction $\pi\colon\Z\to\Zm2$,
$\pb\pi{\rk_{\Zm2}}$ is regular, a field being von Neumann regular, and vanishes at $4$
and $2$. (b) Apply \cref{thm:B}(a) with $k=\CC$. (c) Since $\iota(p)=p$, this follows from
\cref{thm:A} on both rings. (d) Here $r(p)\in\Z\cap[0,1]$ for every prime $p$ by \ref{ax:nonneg}
and \cref{lem:facts}(i)(c); apply \cref{lem:pure}(b).
\end{proof}

\section{Factorization through an epimorphism}\label{sec:epic}


\begin{definition}[epimorphisms]\label{def:epic}
A ring homomorphism $f\colon R\to S$, with $S$ a type of a universe $w$, is \emph{epic} if for
every ring $W$ that is a type of $w$ and all ring homomorphisms $g,h\colon S\to W$, $g\circ f=h\circ f$
implies $g=h$.
\end{definition}

This section proves \cref{cor:E}. Jaikin-Zapirain states uniqueness for epic star-regular
$R$-rings with equal induced ranks \cite[Theorem~6.3]{JaikinBase}, and Hanfeng Li compares ranks
along one ring epimorphism \cite[Theorem~8.1]{LiExtended}. Gardner shows that an element of a unital extension lies in the dominion of a subring
exactly when it has the form $XPY$ with $XP$ and $PY$ over the subring, and that a von Neumann
regular ring with identity has no proper epimorphic extension \cite[Theorems~1.1 and~1.6,
pp.~152--155]{Gardner1975}. Yin states that for a ring epimorphism $R\to D$ the graph of every
element of $D$ is defined on left $D$-modules by pp equations over $R$, and that a rank on $R$ comes
from $D$ exactly when it gives equal dimensions to pp formulas over $R$ that agree on $D$-modules
\cite[Statement, and Argument, Graphs over the original ring]{Yin1040}.

\begin{proof}[Proof of \cref{cor:E}]
\emph{Lifting.} If $i\colon R\to V$, $f\colon R\to U$, $j\colon V\to W$, $k\colon U\to W$ are ring
homomorphisms, $i$ epic, $U$ von Neumann regular, $k$ injective and $j\circ i=k\circ f$, then
$g\circ i=f$ and $k\circ g=j$ for a ring homomorphism $g\colon V\to U$. For a finite set
$\Phi$ of triples $(a,x,z)\in U\times W^2$ the system $y_1=1$, $y_{k(a)x+z}=ay_x+y_z$ is solved by
$y_l=l$ after applying $k$, hence by some $y^\Phi\colon W\to U$ (\cref{lem:facts}(ii)(b)). Let $G$ be
the ring of germs of $W$-valued functions of $\Phi$ for $\Phi$ large under inclusion, $F\colon W\to G$
the constant germs and $b(x)$ the germ of $\Phi\mapsto k(y^\Phi_x)$: $b$ is additive, $b(1)=1$,
$b(k(a)x)=F(k(a))b(x)$, and $b(x)=F(x)$ only if $x\in k(U)$. On the group $W\times G$ let
$T_0(w)(x,y)=(wx,F(w)y)$ and $T(w)=\Psi^{-1}T_0(w)\Psi$ with $\Psi(x,y)=(x,y-b(x))$, so that
$T(w)(x,y)=(wx,F(w)(y-b(x))+b(wx))$. Both are ring homomorphisms from $W$ to the endomorphisms of
$W\times G$, and they agree on $k(U)\supseteq j(i(R))$ by the third property of $b$, so
$T\circ j=T_0\circ j$ by epicity of $i$. At $(1,1)$ this gives $b(j(v))=F(j(v))$, so $j(v)=k(g(v))$
for some $g(v)\in U$, and injectivity of $k$ makes $g$ a ring homomorphism with $g\circ i=f$.

(a) \Cref{prop:common-target} for $f_1,f_2$ gives a ring $W$ with a faithful rank $w$ and
$j_i\colon U_i\to W$ with $j_1\circ f_1=j_2\circ f_2$ and $s_i=\pb{j_i}w$; $j_2$ is injective as $s_2$
is faithful. Lifting ($i=f_1$, $f=f_2$, $j=j_1$, $k=j_2$) gives $g$, unique by epicity of $f_1$, and
$s_2(g(A))=w(j_1(A))=s_1(A)$; as $s_2$ is faithful, $g$ is injective if and only if $s_1$ is. If $U_1$
is von Neumann regular, so is $g(U_1)$, and if $f_2$ is epic, lifting ($i=f_2$, $f=g\circ f_1$,
$j=\mathrm{id}$, $k$ the inclusion of $g(U_1)$) shows $g(U_1)=U_2$. (b) $g'(y)=g(y^*)^*$ is a ring homomorphism with
$g'\circ f_1=g\circ f_1$, so $g'=g$, and $g'(y^*)=g(y)^*$. (c) Take $s=\rk_\Q$ and $r=\pb{\pi_1}s$; the
remaining clauses are immediate except $r((0,1))=0$ with $(0,1)\ne0$, and
$g(\pi_1(0,1))=g(0)=0\ne(0,1)$.
(d) Under the hypotheses of its first sentence, the homomorphism $g$ of (a) is injective as $s_1$ is
faithful and surjective as $U_1$ is von Neumann regular and $f_2$ is epic, hence a ring isomorphism
$e$ with $e\circ f_1=f_2$; every such isomorphism is a homomorphism $g$ as in (a), so it is this one
and satisfies $s_1=\pb e{s_2}$. In the situation of (b), every ring isomorphism $e$ with
$e\circ f_1=f_2$ is such a $g$, so (b) applies to it.
\end{proof}

\section{Minimal regular extensions of states}\label{sec:states}


\begin{definition}[projective states]\label{def:state}
A \emph{projective state} on a ring $R$ assigns to every $n\in\N$ and every $e\in\Mn nR$ a real
number $\chi(e)$ such that, for all idempotent matrices $e\in\Mn mR$ and $f\in\Mn nR$,
$\chi(e)\ge0$, $\chi(\dsum ef)=\chi(e)+\chi(f)$, and $\chi(e)=\chi(f)$ whenever $xy=e$ and
$yx=f$ for some $x\in\RM Rmn$ and $y\in\RM Rnm$; moreover $\chi(\I1)=1$. No condition is imposed
on the values at matrices that are not idempotent.
\end{definition}

This section proves \cref{thm:C} on minimal ranks and projective states; regularity enters only
through the criterion of \cref{thm:A}.

Yin states the equivalence of the rank condition with the existence of a rank, existence on nonzero
stably finite rings and the extension of normalized positive states on $K_0(R)$ to ranks, without
regularity or minimality \cite[Statement, items~1 and~2]{Yin0662}; its proof compares $n$ diagonal
copies of one matrix with $n+2^h-1$ copies of another, $h$ the number of erasure steps
\cite[Argument, Shifting the two parts of the diagonal, (3)]{Yin0662}. Yin also describes the
minimal ranks on $E\otimes_{Z(E)}A$ for a simple von Neumann regular ring $E$ complete for a
faithful rank and a nonzero commutative algebra $A$, also an algebra over $Z(E)$, countably
generated over an uncountable algebraically closed field \cite[Statement, Order
reconstruction]{Yin1041}.

\begin{proof}[Proof of \cref{thm:C}]
Let $d$ be the dimension of \cref{sec:defs} for the rank in use.

\smallskip\noindent\textit{Step 1 (split rank).} Put $S_cr=r_{K_c}+r_{L_c}$. By \cref{lem:restriction}(a)
it satisfies the rank axioms except at $\I1$, and \cref{lem:dimension}(d) for multiplication by $c$
gives $(S_cr)(\I1)=d(K_c)+d(L_c)=1$; so $S_cr$ is a rank. For the image $V=A\top_n$ of $A$ and $D=c\I m$
it gives $r(A)=d(V)=d(V\cap\ker D)+d(DV)$, while $AK_c^n\le V\cap\ker D$ and $AL_c^n$ is equivalent to
$DV$ as $cA=Ac$; so $S_cr\le r$. As $cK_c=0$ and $cL_c$ is equivalent to $L_{c^2}$, $(S_cr)(c)=r(c^2)$.
So a strict drop $r(c^2)<r(c)$ gives a rank $S_cr$ strictly below $r$, equal to $r$ on idempotents by
Step~2.

\smallskip\noindent\textit{Step 2 (clause (7)).} For idempotent $e\in\Mn nR$ the images $E,F$ of $e$,
$\I n-e$ have sum everything and intersection $0$ ($z=ea=(\I n-e)b$ gives $z=ez=0$), so
$r(e)+r(\I n-e)=d(E+F)+d(E\wedge F)=n$ by \cref{lem:dimension}. For $s\le t$ this forces $s(e)=t(e)$.

\smallskip\noindent\textit{Step 3 (minimal ranks).} The infimum $t_*$ of a nonempty chain of ranks
is a rank; for $\oplus$ use $t_*(\dsum AB)\le t(A)+t(B)\le t_1(A)+t_2(B)$ with $t$ the smaller of
$t_1,t_2$. By Zorn's lemma some $s\le r$ is minimal.

\smallskip\noindent\textit{Step 4 (clauses (5) and (6)).} For minimal $s$ and $c\in\N$, Step~1 and
minimality give $s\le S_cs$, so $s(c)\le s(c^2)\le s(c)$, and $s$ is regular by \cref{thm:A}; this is
(6). For (5) take $s\le r$ minimal by Step~3; it is regular by (6), and $s(e)=r(e)$ by (7).

\smallskip\noindent\textit{Step 5 (comparison and repetition).} Write $P\preceq Q$ if $P$ arises from
$Q$ by finitely many moves $B\mapsto LBC$ and $\ut AED\mapsto\dsum AD$ (blocks indexed by finite
sets). Take the quotient by $P\sim Q$ if $P\preceq Q$ and $Q\preceq P$. Each generating move is
preserved by adjoining a block diagonal summand, up to permutations, so $\oplus$ descends to a
commutative monoid $\mathcal M$, ordered by $\preceq$ compatibly with addition, with the empty
class least, $[\I k]=k[\I1]$, and $[P]\le N[\I1]$ for $P$ with $N$ columns, as $P=P\I N\I N$. This
is the matrix Malcolmson semigroup of Hung and Li, whose states composed with the quotient map are
exactly the ranks \cite[Definition~3.1, p.~8, and p.~9]{HungLi}; they state the existence criterion
\cite[Proposition~3.2, p.~9]{HungLi} and the extension of states from a subsemigroup with the range
of values at one element \cite[Theorem~A.2, pp.~33--34]{HungLi}. If $e$ is idempotent and $e\preceq Q$, some $c\in\N$ gives $e^{\oplus l}=AQ^{\oplus(l+c)}B$
for every $l\ge1$ and some $A,B$. Indeed, along the moves from $Q$ to $e$ keep, for the current matrix
$P$, matrices $U,V$ over $R[[X]]$, with $X$ central, such that $UQV\equiv X^cP\pmod{X^{c+1}}$: start with $c=0$, $U=V=\I{}$; a product move replaces
$U,V$ by $LU,VC$ and keeps $c$; an erasure replaces $c$ by $2c+1$ and $U,V$ by
$\diag(X\I{},\I{})\phi(U)$, $\phi(V)\diag(\I{},X\I{})$, with $\phi$ the substitution $X\mapsto X^2$,
multiplying the blocks $A,E,0,D$ of $\phi(UQV)$ by $X,X^2,1,X$. After $h$ erasures $c=2^h-1$, so
this is the comparison of the proof of \cite{Yin0662} cited above. The entrywise Toeplitz map
$a\mapsto(a_{i-j})_{i,j<l+c}$ ($0$ for $i<j$), with indices read in time-major order after a
permutation, is multiplicative and sends $Q$ to $Q^{\oplus(l+c)}$; at $UQV$, its rows $i+c$ and
columns $j$, $i,j<l$, form $T$, which factors through $Q^{\oplus(l+c)}$ and has time blocks $e$ for
$i=j$ and $0$ for $i<j$. So $Z=F(T-F)F$, $F=e^{\oplus l}$, is nilpotent, $ZF=Z$, $FTF=F+Z$ and
$\bigl(\sum_{k<l}(-Z)^k\bigr)FTF=F$.

\smallskip\noindent\textit{Step 6 (ordered extension).} Let $M$ be a commutative monoid with a
preorder compatible with addition and $u\in M$ with $0\le x\le N_xu$, $N_x\in\N$, for each $x\in M$.
An additive monotone $v$ on a submonoid $S\ni u$ with $v(u)=1$ extends to $M$: let $v$ on
$S'\supseteq S$ be maximal (Zorn) and $x\in M$; below, $s,s',s_2,s_2'\in S'$ and $a,b>0$. If
$s+mx\le s'+mx$, then $js\le js'+mx\le js'+mN_xu$ for all $j$, so $v(s)\le v(s')$. Call
$(v(s)-v(s'))/a$ a lower constraint if $s+mx\le s'+(m+a)x$, and $(v(s_2')-v(s_2))/b$ an upper
constraint if $s_2+(n+b)x\le s_2'+nx$. Lower constraints exist since $0\le x$, and upper
constraints exist since $x\le N_xu$. Adding $b$ copies of the first relation to $a$ copies of the
second and applying the comparison just proved puts every lower constraint below every upper
constraint. Their supremum $t$ therefore exists, lies in $[0,N_x]$, and satisfies both families.
Considering separately the three possibilities for the difference of the coefficients of $x$ proves
monotonicity of $s+mx\mapsto v(s)+mt$ on $S'+\N x$; applying this in both directions to equal
presentations proves well-definedness, and additivity is immediate. By maximality $x\in S'$.

\smallskip\noindent\textit{Step 7 (clauses (1) and (4)).} For $w$ as in Step~6 on $\mathcal M$,
$A\mapsto w([A])$ is a rank, as $AB\preceq A,B$ and $\dsum AB\preceq\ut ACB$ are moves. If
$P=AQB$ with $P,Q$ idempotent, $x=PAQ$, $y=QBP$ give $xy=P$ and an idempotent $g=yx$ with
$Qg=gQ=g$. The row $\cat g{Q-g}$ and the column with entries $g,Q-g$ have the products $Q$ and
$\dsum g{(Q-g)}$, so $\chi(P)=\chi(g)\le\chi(g)+\chi(Q-g)=\chi(Q)$. By Step~5,
$e\preceq e'$ gives $l\chi(e)\le(l+c)\chi(e')$ for all $l$, so $\chi(e)\le\chi(e')$; Step~6 on classes
of idempotents yields $r$ with $r(e)=\chi(e)$, and (5) gives (4). Under the rank condition
$\I k\preceq\I{k'}$ gives $kl\le k'(l+c)$ by Step~5, so $k\le k'$ (take $l=k'c+1$); Step~6 on the
multiples of $[\I1]$ and Step~4 give a regular rank $\pb ft$, $t$ on a regular ring, whose quotient
by \cref{lem:facts}(i)(g) is regular with a faithful rank. Conversely pullbacks of $s$ are ranks,
and \cref{lem:facts}(i)(e) applies.

\smallskip\noindent\textit{Step 8 (clauses (2) and (3)).} In (1), $U\ne0$ as $s(\I1)\ne s(0)$, so
for simple $R$ the kernel is zero. If $R\ne0$ is stably finite and $GF=\I m$, $F\in\RM Rnm$, $n<m$,
padding $F$ by zero rows and $G$ by zero columns gives $G'F'=\I m$, hence $F'G'=\I m$ by stable
finiteness, although the last row of $F'G'$ is $0$ and $1\ne0$; so (1) applies.
\end{proof}

In particular a ring $R$ with the rank condition has a regular rank, the pullback of the faithful
rank of \cref{thm:C}(1). If moreover $R$ is countable, there are a countable von Neumann regular ring $U$, a
type of $u$, a faithful rank $s$ on $U$ and a ring homomorphism $f\colon R\to U$ that is injective
if $R$ is simple: take the strong realization of \cref{thm:A} of this regular rank or, for simple
$R$, of the pullback along the injective map of \cref{thm:C}(2), which is faithful
(\cref{def:rank}).

\section{A matrix test and its first failure}\label{sec:test}


\begin{definition}[the matrix test]\label{def:test}
Let $r$ be a rank on $R$ and $n\in\N$. For $X,J_0,J_1\in\Mn nR$ let $\Test(X,J_0,J_1)$ be the
inequality
\[
r(\cat{J_0X}{J_1X})\le r(X)+r(X^2)+2r((X+\I n)J_0-J_0X)+2r((X+\I n)J_1-J_1X).
\]
The rank $r$ \emph{satisfies the matrix test in size $n$} if $\Test(X,J_0,J_1)$ holds for all
$X,J_0,J_1\in\Mn nR$. For $p,b\in\N$ put $\sz p=2^{p+1}-1$ and let $\lv p,\dy pb\in\Mn{\sz p}R$ be
the matrices whose entries, with rows and columns indexed by $i,j\in\{1,\dots,\sz p\}$, are
\[
(\lv p)_{ij}=\begin{cases}p\tm\fl{\log_2 j}&i=j,\\0&i\ne j,\end{cases}\qquad
(\dy pb)_{ij}=\begin{cases}1&i=2j+b,\\0&\text{otherwise.}\end{cases}
\]
Thus $\dy pb$ sends the unit vector $e_j$ to $e_{2j+b}$, where $e_i=0$ for $i>\sz p$.
\end{definition}

For a prime $p$, and for $b=0,1$, consider the tree in \cref{def:test}: the root $e_1$ has the
children $\dy p0e_1=e_2$ and $\dy p1e_1=e_3$, and the diagonal entry of $\lv p$ drops by one from
each vertex to its children, so both $\dy pb$ intertwine $\lv p+\I{}$ with $\lv p$, and $\Test$
forces $r(p)=r(p^2)$ at the root (Step~2 below). The tree is the first failure of the length
rank on $\Zm{p^2}$ (\cref{thm:D}(iii)).

The rank of \cref{thm:D}(iii) is, for each $p$, one of the normalized length ranks that Jaikin-Zapirain and
López-Álvarez list among the extreme ranks of a left Artinian local ring whose radical is generated
by a central element \cite[Proposition~2.3, p.~11]{JaikinLopez2020}, and López-Álvarez shows that
it is not regular for $p=2$ \cite[Example~2.1.13, p.~56]{Lopez2021}.

\begin{proof}[Proof of \cref{thm:D}]
\emph{Step 1: a regular rank satisfies the test.} Entrywise maps commute with every operation in
$\Test$, so it suffices to take a von Neumann regular ring $U$, a rank $s$ on $U$ and
$X,J_0,J_1\in\Mn nU$. Let $d$ be the dimension of \cref{sec:defs} for $s$; formulas in $n$
coordinates are written by their solution sets, with $\im H=H\top_n$ and $V\cap W=V\wedge W$, and
every inclusion below holds in every module. By \cref{lem:dimension}, $0\le d(V)\le d(W)\le n$ for
$V\le W$, $d(V)=d(V\cap\ker H)+d(HV)$, $d(\im H)=s(H)$, $d(\ker H)=n-s(H)$,
$d(V\times W)=d(V)+d(W)$, and hence $d(V\cap W)\ge d(V)+d(W)-n$. Put $T_j=X+j\I n$,
$F_j=\im T_j\cap\ker T_j$ and $f_j=d(F_j)$ for $j\in\N$, $D_b=(X+\I n)J_b-J_bX$, $\Phi=\cat{J_0}{J_1}$
and
\[
C=2s(X)-s(\cat{J_0X}{J_1X})+2s(D_0)+2s(D_1).
\]
(a) $f_0=s(X)-s(X^2)$: apply the first identity to $H=X$ and $V=\im X$, noting $X\im X=\im X^2$.

(b) $F_j\subseteq\im X$. Let $a\in U$ with $jaj=j$. As $j$ is central, $e=ja$ satisfies
$ex=axj=ax(jaj)=exe$ and $exe=(jaj)xa=jxa=xe$ for all $x\in U$, so $e$ is central, and $c=aja$
satisfies $jcj=j$ and $cx=axe=exa=xc$. If $z=T_jy$ and $T_jz=0$, then $Xz+jXy=-j^2y$, hence
$X(y-c(z+jy))=Xy+cj^2y=Xy+jy=z$.

(c) For each $b$ let $F_j^b=T_j\{y:T_j^2y=0,\ D_by=0,\ D_bT_jy=0\}$. Since
$F_j=T_j\ker T_j^2$, the two added equations cost at most $s(D_b)$ and $s(D_bT_j)\le s(D_b)$, and
passing to the image under $T_j$ loses no more than this, so $d(F_j^b)\ge f_j-2s(D_b)$. If
$D_by=0$ then $T_{j+1}J_by=J_bT_jy$; applied to $y$ and to $z=T_jy$ this gives
$J_bF_j^b\subseteq F_{j+1}$.

(d) Since $\Phi(\im X)^2=\im\cat{J_0X}{J_1X}$ and $d((\im X)^2)=2s(X)$, the first identity for
$\Phi$ on $(\im X)^2$ and on its subgroup $F_j^0\times F_j^1$ (by (b) and (c)), whose image lies in
$F_{j+1}$, gives $s(\cat{J_0X}{J_1X})\le f_{j+1}+2s(X)-d(F_j^0)-d(F_j^1)$, that is,
$2f_j\le f_{j+1}+C$.

(e) Let $\sigma\le n$ be the supremum of the $f_j$. Then $2f_j\le\sigma+C$ for every
$j$, so $\sigma\le(\sigma+C)/2$, and $f_0\le\sigma\le C$. By (a) this is $\Test(X,J_0,J_1)$.

\emph{Step 2: the tree forces $r(p^2)=r(p)$.} Let $p$ be a prime, $X=\lv p$, $J_b=\dy pb$, and
assume $\Test(X,J_0,J_1)$ for $r$; (a) holds for $d$ taken for $r$, as it uses no regularity. The entries of $(X+\I{})J_b$ and of $J_bX$ at
$(2j+b,j)$ are $p\tm\fl{\log_2(2j+b)}+1$ and $p\tm\fl{\log_2j}$, which agree because
$\fl{\log_2(2j+b)}=\fl{\log_2j}+1\le p$, and all other entries vanish; so $D_0=D_1=0$. Let $x=Xu$
and $y=Xv$ with $J_0x+J_1y=0$. The coordinates $i\ge2^p$ of $x$ and $y$ vanish since $X_{ii}=0$
there, and for $i<2^p$ the coordinates $2i$ and $2i+1$ of $J_0x+J_1y$ are $x_i$ and $y_i$. Thus
$(\im X)^2\cap\ker\Phi=0$, so $r(\cat{J_0X}{J_1X})=2r(X)$ by the first identity, and the test
reads $2r(X)\le r(X)+r(X^2)$, that is, $d(F_0)\le0$. By \cref{prop:splitting}(a),
$d(K_p\wedge L_p)=r(p)-r(p^2)$. If $x=py$ and $px=0$, then $xe_1=X(ye_1)$ and $X(xe_1)=0$, as
$X_{11}=p$; so $K_p\wedge L_p$ lies in the projection of $F_0$ to the first coordinate, of dimension
at most $d(F_0)\le0$ by \cref{lem:dimension}(b) and (c). Hence $r(p)\le r(p^2)$, and
$r(p^2)\le r(p)$ by \ref{ax:mul}.

\emph{(i) and (ii).} The forward implications are Step~1, in size $\sz p$ for (ii). The hypothesis
of (i) contains that of (ii), and under (ii) Step~2 gives $r(p^2)=r(p)$ for every prime $p$, so $r$
is regular by \cref{thm:A}(a).

\emph{Step 3: the length rank.} Let $R=\Zm{p^2}$ and $\ell(V)=\log_p\card V\in\N$ for finite
$R$-modules $V$, so $t(M)=\ell(\im M)/2$ and $\ell(V)=\ell(V\cap\ker g)+\ell(gV)$. Then $t$
is a rank: $\im AB=A(\im B)\subseteq\im A$, $\im(\dsum AB)=\im A\times\im B$, and
$(a,b)\mapsto(a+Cy_b,b)$, with a chosen $y_b$ such that $By_b=b$, injects $\im A\times\im B$ as a set
into $\im\ut ACB$. In length units put
$C_\ell=\ell((\im X)^2\cap\ker\Phi)+2\ell(\im D_0)+2\ell(\im D_1)$. By the first identity of Step~1
applied to $\Phi$ on $(\im X)^2$, as in Step~1(d), $C_\ell=2C$ for $C$ of Step~1 formed with $t$ in
place of $s$, and by Step~1(a) failure of $\Test(X,J_0,J_1)$ for $t$ means $\ell(F_0)>C_\ell$. For the tree
$C_\ell=0$ by Step~2 and $0\ne pe_1\in F_0$, so $t$ fails the test in size $\sz p$ and is not
regular by (i).

\emph{Step 4: no failure below $\sz p$.} Let $X,J_0,J_1\in\Mn nR$ violate the test, that is, $\ell(F_0)>C_\ell$; put
$V=R^n$, $f_j=\ell(F_j)$ and $B_j=\ker T_j^2$; $i-j$ is a unit of $R$ whenever $i\ne j$ and $\abs{i-j}<p$.

(a) Steps 1(c) and 1(d), with $\ell$ in place of $d$ and $\ell(\im D_b)$ in place of $s(D_b)$, give
$2f_j\le f_{j+1}+C_\ell$ whenever $F_j\subseteq\im X$. This holds for $j=0$, and for $0<j<p$ because
$Xz=-jz$ gives $z=X(-j^{-1}z)$. By induction from $f_0\ge C_\ell+1$, $f_j\ge C_\ell+2^j$ for $0\le j\le p$.

(b) $\ell(B_j)\ge2f_j$, since $F_j\subseteq B_j\cap\ker T_j$ and $F_j\subseteq T_jB_j$.

(c) Each $B_c$ is stable under every polynomial in $X$. If $c'-c$ is a unit, $x\in B_c$ and
$T_{c'}x=0$, then $T_cx=-(c'-c)x$ and $0=T_c^2x=(c'-c)^2x$, so $x=0$; applied twice, $T_{c'}^2$ is
injective on $B_c$. By induction on $k$, $(B_1+\dots+B_k)\cap B_c=0$ whenever $i-c$ is a unit for
$1\le i\le k$: if $w+v\in B_c$ with $w\in B_1+\dots+B_{k-1}$ and $v\in B_k$, then $T_k^2(w+v)$ lies in
$(B_1+\dots+B_{k-1})\cap B_c=0$, so $w+v=0$ by injectivity of $T_k^2$ on $B_c$. Hence, counting
fibres of $(w,v)\mapsto w+v$, $\ell(B_1+\dots+B_p)=\sum_{j=1}^p\ell(B_j)$.

(d) By (a), (b) and (c),
\[
2n=\ell(V)\ge\sum_{j=1}^p\ell(B_j)\ge\sum_{j=1}^p(2C_\ell+2^{j+1})=2pC_\ell+2(2^{p+1}-2).
\]
Suppose $n<\sz p$. Then all these inequalities are equalities:
\[
C_\ell=0,\qquad\ell(B_j)=2^{j+1}\quad(1\le j\le p),\qquad B_1+\dots+B_p=V.
\]
Now $C_\ell=0$ means $(\im X)^2\cap\ker\Phi=0$ and $(X+\I n)J_b=J_bX$, so
\[
X\Phi(u_0,u_1)=\Phi((X-\I n)u_0,(X-\I n)u_1).
\]
Also $1\le f_0$ and $2f_0\le f_1\le\ell(B_1)/2=2$, so
$f_0=1$.

(e) Put $B=B_{p-1}$. As $-(p-1)$ is a unit, $X$ is injective on $B$ by (c) and preserves it, so
$XB=B$ by counting and $B\subseteq\im X$. Since $T_pJ_b=J_bT_{p-1}$, $\Phi(B\times B)\subseteq B_p$; $\Phi$ is
injective on $B\times B\subseteq(\im X)^2$ and $\ell(B\times B)=2^{p+1}=\ell(B_p)$, so
$\Phi(B\times B)=B_p$. Let $G=(X-\I n)B\cap\ker(X-\I n)$. We claim $F_0=\Phi(G\times G)$. Let
$x=Xy$ with $Xx=0$ and write $y=w+v$ with $w\in B_1+\dots+B_{p-1}$ and $v\in B_p$. Then
$X^2w=-X^2v$ lies in $(B_1+\dots+B_{p-1})\cap B_p=0$, so $w\in B_0\cap(B_1+\dots+B_{p-1})=0$, by
(c) both times. Write $v=\Phi u$ with $u\in B\times B$; then $\Phi((X-\I n)^2u)=X^2y=0$ with
$(X-\I n)^2u\in B\times B$, so $(X-\I n)^2u=0$ and $x=X\Phi u=\Phi((X-\I n)u)\in\Phi(G\times G)$.
Conversely, for $u\in B\times B$ with $(X-\I n)^2u=0$, $\Phi((X-\I n)u)=X\Phi u$ lies in $\im X$ and is
killed by $X$. As $\Phi$ is injective on $G\times G\subseteq B\times B$, $f_0=2\ell(G)$ is even,
contradicting $f_0=1$. Hence $n\ge\sz p$, which with Step~3 proves (iii).
\end{proof}

For $N\in\N$ and a prime $p\ge N$, every size in which the rank of \cref{thm:D}(iii) fails the matrix
test is at least $\sz p>p\ge N$; this proves the statement on cutoffs after \cref{thm:D}.

The two products of the test may be merged into one: a rank $r$ on a ring $R$ is regular if and only
if
\[
r(J_0X+J_1XT)\le r(X)+r(X^2)+2r((X+\I n)J_0-J_0X)+2r((X+\I n)J_1-J_1X)
\]
for all $n\in\N$ and $X,J_0,J_1,T\in\Mn nR$. Indeed $J_0X+J_1XT$ is $\cat{J_0X}{J_1X}$ times the
block column with blocks $\I n$ and $T$, so \ref{ax:mul} and \cref{thm:D}(i) give one direction.
Conversely, for $X,J_0,J_1\in\Mn nR$ put $X'=\dsum X0$, $J'_b=\dsum{J_b}0$ and
$T'=\ut0{\I n}0$ in size $2n$; then $J'_0X'+J'_1X'T'$ has the rows of $\cat{J_0X}{J_1X}$ followed
by zero rows, each term on the right keeps its rank by \ref{ax:sum}, and the inequality for
$X',J'_0,J'_1,T'$ is $\Test(X,J_0,J_1)$ by \cref{lem:facts}(i)(a) and \ref{ax:mul}.

\section{Linear rank inequalities and computability}\label{sec:forms}

\begin{definition}[profiles]\label{def:profiles}
A \emph{profile} of arity $N\in\N$ is a function $h$ from the subsets of $\nset N$ to $\RR$. It is a \emph{polymatroid} if $h(\emptyset)=0$, $h(S)\le h(T)$ whenever $S\subseteq T$, and
$h(S\cup T)+h(S\cap T)\le h(S)+h(T)$ for all $S,T$. Let $r$ be a rank on $R$, $m\in\N$, and for
$i\in\nset N$ let $n_i\in\N$ and $A_i\in\RM Rm{n_i}$. Put $n=n_0+\dots+n_{N-1}$ and fix a bijection
$\sigma$ from $\nset n$ to the set of pairs $(i,c)$ with $i\in\nset N$ and $c\in\nset{n_i}$. For
$S\subseteq\nset N$, $\cols AS\in\RM Rmn$ is the matrix whose column $\sigma^{-1}(i,c)$ is column $c$
of $A_i$ if $i\in S$ and zero if $i\notin S$; the profile $\prof rA$ is $\prof rA(S)=r(\cols AS)$. $\Pu N$ is the set of profiles $\prof se$ with $U$ a von Neumann regular
ring, a type of $u$, $s$ a faithful rank on $U$, $m\in\N$, and $e_i\in\Mn mU$ idempotent for every
$i$. $\Ru N$ is the set of profiles $\prof rA$ with $R$ a ring, a type of $u$, $r$ a regular rank on
$R$, $m\in\N$, and arbitrary $n_i\in\N$ and $A_i\in\RM Rm{n_i}$.
\end{definition}

By \cref{lem:facts}(i)(a) the profile $\prof rA$ does not depend on the choice of $\sigma$.

\begin{definition}[linear rank forms]\label{def:forms}
A \emph{form} of arity $N$ is a function $a$ from the subsets of $\nset N$ to $\Z$, evaluated on a profile $h$ by $a(h)=\sum_{S\subseteq\nset N}a(S)h(S)$. For a finite list
$l=(l_0,\dots,l_{L-1})$ of integers, $\rd Nl$ is the form with $\rd Nl(S)=l_k$ for
$k=\sum_{i\in S}2^i$ if $k<L$, and $\rd Nl(S)=0$ otherwise. For forms $a,b$ of arity $N$ and
$(p,q)\in\N^2$, the form $qa-pb$ is $S\mapsto q\,a(S)-p\,b(S)$. For a set $D$ of profiles of arity
$N$, a form $a$ is \emph{valid} on $D$ if $a(h)\ge0$ for every $h\in D$. A predicate on lists of
integers or on $\N^2$ is \emph{computable} if its characteristic function is computable for the
standard encodings of integer lists and natural pairs.
\end{definition}

\begin{definition}[upper semicomputable reals]\label{def:ratio}
A nonnegative real number $\alpha$ is \emph{upper semicomputable} if there is a computable sequence
$n\mapsto(a_n,b_n)\in\N^2$ such that $a_n/(b_n+1)$ is nonincreasing in $n$ and converges to $\alpha$.
\end{definition}

\begin{proposition}\label{prop:model}
Let $N\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every ring $R$, a type of $u$, every rank $r$ on $R$, every $m\in\N$, all $n_i\in\N$ and
all $A_i\in\RM Rm{n_i}$ $(i\in\nset N)$, the profile $\prof rA$ is a polymatroid.
\item $\Ru N=\Pu N$.
\item For every field $K$, every $K$-algebra $R$ that is a type of $u$, every rank $r$ on $R$,
every $m\in\N$, all $n_i\in\N$ and all $A_i\in\RM Rm{n_i}$, the profile $\prof rA$ lies in $\Pu N$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The pp image $V_S$ of $\cols AS$ is the sum of the images of the $A_i$ with $i\in S$ and has
dimension $\prof rA(S)$ by \cref{lem:dimension}. Thus $V_\emptyset=0$, $V_S\subseteq V_T$ for
$S\subseteq T$, $V_{S\cup T}\subseteq V_S+V_T$ and $V_{S\cap T}\subseteq V_S\cap V_T$; monotonicity
and the modular identity of \cref{lem:dimension} give the polymatroid conditions.
(b) If $B_iC_i=A_i$ for every $i$, then $\prof rA\le\prof rB$ pointwise. A regular $r$ is $\pb fs$
with $s$ faithful on a von Neumann regular ring $U$, a type of $u$ (pass to the quotient of
\cref{lem:facts}(i)(g), again von Neumann regular), and applying $f$ entrywise keeps the profile.
With $f(A_i)X_if(A_i)=f(A_i)$ (\cref{lem:facts}(ii)(a)), $e_i=f(A_i)X_i$ is idempotent
and $e_if(A_i)=f(A_i)$, so comparison in both directions gives $\prof rA=\prof se\in\Pu N$.
Conversely $\prof se\in\Pu N$ is the profile of the regular rank $\pb{\mathrm{id}}s$.
(c) By \cref{thm:B}(a), $r$ is regular; apply (b).
\end{proof}

\begingroup\lettered{F}
\begin{theorem}\label{thm:F}
\begin{enumerate}[label=(\roman*)]
\item Let $\alpha$ be a nonnegative upper semicomputable real number. There are $N\in\N$ and forms
$A,B$ of arity $N$ with $A(h)\ge0$ and $B(h)\ge0$ for every polymatroid $h$ of arity $N$ such that,
for $D=\Pu N$ and for $D=\Ru N$, $\alpha B(h)\le A(h)$ for every $h\in D$, and for every
$\epsilon>0$ some $h\in D$ has $B(h)>0$ and $A(h)<(\alpha+\epsilon)B(h)$.
\item Let $\alpha\in\RR$. Forms $A,B$ of arity $1$ with the properties of (i) exist if and only if
$\alpha=p/q$ for some $p,q\in\N$ with $q>0$, and for such $\alpha$ there are no forms of arity $0$
with these properties.
\end{enumerate}
\end{theorem}
\endgroup

\begin{proof}
(i) Choose $\ell\in\N$ with $\ell>\alpha$. A code $(a_n,b_n)$ of $\alpha$ gives the code
$(a_n,(b_n+1)\ell-1)$ of $\alpha/\ell\in[0,1]$, and forms $A,B$ with the properties of (i) for $\alpha/\ell$
give $\ell A,B$ with these properties for $\alpha$, with tolerance $\epsilon/\ell$ for $\epsilon$. So let
$\alpha\le1$. By \cref{prop:machine} there are a well formed machine with $k_0>0$ counters and reals
$\beta_m\le1$ such that, for every $m$, it computes $(m,T,\beta_m)$ for some $T$, with
$\alpha\le2\beta_m$ for all $m$ and, for every $\epsilon>0$, some $m$ with $2\beta_m<\alpha+\epsilon$.
Let $E=((s_j,t_j))_{j<k}$ be its system (\cref{sec:system}); its letters $P$ and $Z$ occur in it.
For a rank $r$ on a ring $S$ and an assignment $v$ in $\Mn nS$ put
$\delta_r(v)=\sum_{j<k}r(t_j(v)-s_j(v))$. With $K=19\cdot11\cdot64\,(106+2k_0)$, \cref{prop:uniform},
as $\frac{69}7\le19$, gives the uniform bound
\[
\alpha\,r(v_P)\le2r(v_Z)+K\delta_r(v)\quad\text{for every ring }S\text{, a type of }u,
\text{ every rank }r\text{ on }S\text{, every }n\in\N\text{ and every }v.
\]
Let $\Delta$ and $R_t$ be the forms of arity $N$ of \cref{sec:circuit} for $C(E)$, $c$ the cost
and $t^p(v)$ the value with $1$ read as $p$ of \cref{cor:reevaluation}, and
$C_*=\sum_{j<k}(c(s_j)+c(t_j)+1)$. By \cref{cor:reevaluation}, for every von Neumann regular ring
$U$, a type of $u$, every rank $r$ on $U$, every $m$ and all idempotents $e_i\in\Mn mU$, with
$h=\prof re$, for which $\Delta(h)\ge0$ as shown below, there are an idempotent $p$ and $v$ with $pv_i=v_i=v_ip$ satisfying,
as $284\le1000$, the common-corner bound
\[
r(t_j^p(v)-s_j^p(v))\le(c(s_j)+c(t_j)+1)1000\Delta(h)\ \ (j<k),\qquad
\abs{R_t(h)-r(t^p(v))}\le(c(t)+1)1000\Delta(h)
\]
for every $t$ in the support of $E$. Take $L\in\N$ with $L>1000(KC_*+3)$, $A=2R_Z+L\Delta$ and
$B=R_P$. Both are nonnegative on polymatroids: $R_t$ and $\Delta$ are sums of terms $\Hc XY\ge0$
(monotonicity) and $\Ic XY\ge h(X\cap Y)\ge0$ (submodularity).

For the lower bound let $h=\prof re\in\Pu N$, so $\Delta(h)\ge0$, with $p,v$ as above. First,
$\alpha\,r(v_P)\le2r(v_Z)+K\sum_jr(t_j^p(v)-s_j^p(v))$. When $r(p)>0$, necessarily $m>0$. On
matrices over the corner ring $p\Mn mUp$, with unit $p$, use the rank of the flattened matrix over
$U$, divided by $r(p)$: the inclusion of the corner preserves addition, multiplication and block
operations, and the identity $p$ of the corner has rank one. Terms evaluate there to $t^p(v)$, so
the uniform bound with $n=1$, multiplied by $r(p)$, is the claim. If $r(p)=0$, then
$r(v_P)=r(pv_P)\le r(p)=0$. As $c(P)=c(Z)=0$ and $0\le\alpha\le1$, the common-corner bound gives
\[
\alpha B(h)\le\alpha\,r(v_P)+1000\Delta(h)\le2R_Z(h)+1000(KC_*+3)\Delta(h)\le A(h).
\]

For the approximation clause, given $\epsilon>0$, choose $m$ with $2\beta_m<\alpha+\epsilon$, and let $\Q_u$
be $\Q$ transported to a type of $u$. By \cref{prop:witness} there is $v$ in $\Mn n{\Q_u}$ with, for
$r=\rk_{\Q_u}$, $r(v_P)>L/(\alpha+\epsilon-2\beta_m)$, $r(v_Z)=\beta_m\,r(v_P)$ and
$\delta_r(v)=1$. The profile $h$ of the circuit at $v$ lies in $\Pu N$ by \cref{prop:model}(c), and
\cref{lem:exact} gives $B(h)=r(v_P)>0$ and $A(h)=2\beta_m\,r(v_P)+L<(\alpha+\epsilon)B(h)$. By
\cref{prop:model}(b) both clauses hold also on $\Ru N$.

(ii) For $\alpha=p/q$, the forms $p\chi$, $q\chi$ with $\chi(\emptyset)=0$, $\chi(\{0\})=1$ are
nonnegative on polymatroids and $(p/q)\,q\chi=p\chi$. The profile of $\rk_{\Q_u}$ and the block
$\I1$ lies in $\Pu1=\Ru1$ by \cref{prop:model}(c),(b) and has value $\rk_{\Q_u}(\I1)=1$ at $\{0\}$
(\cref{lem:facts}(i)(a),(c)), so these forms have the properties of (i). For arity $0$ the only
subset is $\emptyset$ and every profile in $\Pu0$ is a polymatroid, so $b(h)=0$ for every form $b$
and the approximation clause fails. Conversely, on a polymatroid $h$ of arity one
$a(h)=a(\{0\})h(\{0\})$. Given forms $a,b$ of arity $1$ with the properties of (i), some $h\in\Pu1$
has $b(\{0\})h(\{0\})>0$; as $h(\{0\})\ge h(\emptyset)=0$, both factors are positive, and
$a(\{0\})\ge0$. The lower bound at $h$ and the approximation clause at $\epsilon/b(\{0\})$ give
$\alpha\,b(\{0\})\le a(\{0\})<\alpha\,b(\{0\})+\epsilon$ for all $\epsilon>0$, so
$\alpha=a(\{0\})/b(\{0\})$ with $a(\{0\})\in\N$ and $b(\{0\})\in\N$ positive.
\end{proof}

\begin{corollary}\label{cor:witness}
Let $\alpha$ be a nonnegative upper semicomputable real number. There are $N\in\N$ and forms $A,B$
of arity $N$ with the properties of \cref{thm:F}(i) such that, for every field $F$ of
characteristic zero that is a type of $u$ and every $\epsilon>0$, there are $m\in\N$ and
$X_i\in\RM Fm{n_i}$ with $n_i\in\N$ $(i\in\nset N)$ for which $h=\prof{\rk_F}X$ lies in $\Pu N$ and
in $\Ru N$ and satisfies $B(h)>0$ and $A(h)<(\alpha+\epsilon)B(h)$. In particular this holds for
$F=\Q_u$, the field $\Q$ transported to a type of $u$.
\end{corollary}

\begin{proof}
In the proof of \cref{thm:F}(i) for $\alpha\le1$, \cref{prop:witness} applies to every field of
characteristic zero, so the profile giving the approximation clause can be taken over $F$, and it
lies in $\Pu N=\Ru N$ by \cref{prop:model}(c),(b). The passage from $\alpha/\ell$ to $\alpha$ replaces
$A$ by $\ell A$ and keeps these profiles, with tolerance $\epsilon/\ell$.
\end{proof}

\begin{lemma}\label{lem:validity}
Let $N\in\N$, $\alpha\in\RR$, and let $a,b$ be forms of arity $N$ with $\alpha\,b(h)\le a(h)$ for
every $h\in\Pu N$ such that for every $\epsilon>0$ some $h\in\Pu N$ has $b(h)>0$ and
$a(h)<(\alpha+\epsilon)b(h)$. Let $D\in\{\Pu N,\Ru N\}$. The set
$\{a(h)/b(h):h\in D,\ b(h)>0\}$ is nonempty with infimum $\alpha$. If moreover $a(h)\ge0$ and
$b(h)\ge0$ for every polymatroid $h$ of arity $N$, then for all $p,q\in\N$ the form $qa-pb$ is
valid on $D$ if and only if $p\le q\alpha$.
\end{lemma}

\begin{proof}
By \cref{prop:model} take $D=\Pu N$. The approximation clause at $\epsilon=1$ gives an
element of the set, the lower bound makes $\alpha$ a lower bound, and the clause at each
$\epsilon>0$ gives an element below $\alpha+\epsilon$. Under the further hypothesis, $b\ge0$ on $D$
by \cref{prop:model}(a). If $p\le q\alpha$, then $q\,a(h)\ge q\alpha\,b(h)\ge p\,b(h)$. If
$p>q\alpha$, then $\epsilon=(p-q\alpha)/(q+1)$ has $(\alpha+\epsilon)q<p$, and $h$ with $b(h)>0$ and
$a(h)<(\alpha+\epsilon)b(h)$ gives $q\,a(h)<p\,b(h)$, also for $q=0$.
\end{proof}

\begingroup\lettered{G}
\begin{corollary}\label{cor:G}
There are $N\in\N$ and forms $A,B$ of arity $N$ such that, for $D=\Pu N$ and for $D=\Ru N$, none of
the predicates $l\mapsto[\rd Nl$ is valid on $D]$ on finite lists of integers,
$(p,q)\mapsto[qA-pB$ is valid on $D]$ on $\N^2$ and $(p,q)\mapsto[(q+1)A-pB$ is valid on $D]$ on
$\N^2$ is computable.
\end{corollary}
\endgroup

\begin{proof}
Let $H_s(i)$ say that the program with code $i$, run on input $0$ with step bound $s$, halts. It is
primitive recursive and monotone in $s$, and the program halts if and only if $H_s(i)$ for some
$s$. Put
\[
u_s=2-\sum_{i<s,\ H_s(i)}2^{-i-1}=\frac{2^{s+1}-n_s}{2^s},
\]
where $n_s<2^s$ is obtained from $0$ by $n\mapsto2n+[H_s(i)]$ for $i=0,\dots,s-1$. Thus $u_s\ge1$
is nonincreasing with the primitive recursive code $(2^{s+1}-n_s,\,2^s-1)$, and $\lambda=\inf_su_s$
is upper semicomputable with $\lambda\ge1$. If code $i$ halts but not $H_s(i)$, a halting stage
$t\ge\max(s,i+1)$ with $H_t(i)$ gives $\lambda\le u_t\le u_s-2^{-i-1}$. If the cut
$\{(p,q):p\le\lambda q\}$ were computable, so would be the least $s=t(i)$ with
$u_s\le\lambda+2^{-i-2}$, a test of the pair $(2^{i+2}(2^{s+1}-n_s)-2^s,\,2^{s+i+2})$ that succeeds
for some $s$ since $u_s\to\lambda$. Then $H_{t(i)}(i)$ would decide halting on $0$: if program $i$
halted but $H_{t(i)}(i)$ failed, then $\lambda\le u_{t(i)}-2^{-i-1}\le\lambda-2^{-i-2}$.

By \cref{thm:F}(i) take $N$ and forms $A,B$, nonnegative on polymatroids, with
$\lambda B(h)\le A(h)$ on $\Pu N$ and the approximation clause there. By \cref{lem:validity},
$qA-pB$ is valid on $D$ if and only if $p\le\lambda q$, for both $D$, so the second predicate
decides the cut. The binary index $S\mapsto\sum_{i\in S}2^i$ is less than $2^N$ and injective,
since at the largest element of a symmetric difference one side gains $2^i$, more than all smaller
powers together. The list $w(p,q)$ of length $2^N$ whose entry $l$ is the coefficient of $qA-pB$ at
a subset of index $l$ (any subset if there is none) has $\rd N{w(p,q)}=qA-pB$ and is primitive
recursive, as its entries are $qa-pb$ with fixed integers $a,b$. So the first predicate decides the
cut as well. For the third, fix $c\in\N$ with $c>\lambda$ and define $\phi(p,0)=(p(c+1),0)$ and
$\phi(p,q+1)=(p,q)$, a primitive recursive map. If $\phi(p,d)=(a',b')$, then $a'\le\lambda(b'+1)$ if
and only if $p\le\lambda d$, including $d=0$; so by \cref{lem:validity} the third predicate at
$\phi(p,d)$ decides the cut.
\end{proof}

The declaration \texttt{IIP.rankValidity\_fixed\_pi01Complete} of \cite{FranksFixed} asserts
$\Pi^0_1$-completeness of validity over every finite field at every arity from a fixed cutoff on.

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{clareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0177 at commit 2e0b149a and batch B0179 at commit 1abb53ed},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@online{AraClaramunt,
  author={Ara, Pere and Claramunt, Joan}, title={{Sylvester} matrix rank functions on crossed products},
  date={2019-02-18}, eprinttype={arxiv}, eprint={1902.06476v1}
}

@online{ChenUniversal,
  author={Chen, Ruiyang}, title={Universal linear images of entropy and rank cones},
  date={2026-12-15}, eprinttype={arxiv}, eprint={2612.24922v1}
}

@online{ChenValidity,
  author={Chen, Ruiyang},
  title={Undecidability of bag query containment and unconditional linear information inequalities},
  date={2026-12-15}, eprinttype={arxiv}, eprint={2612.24918v1}
}

@online{CrawleyBoevey2021,
  author={Crawley-Boevey, William},
  title={Sylvester rank functions for rings and universal localization},
  organization={BIREP Working Seminar, Universität Bielefeld},
  date={2021-06-17}, url={https://www.math.uni-bielefeld.de/~wcrawley/ss21-crawleyboevey-sylvester-rank-functions.pdf}
}

@misc{FranksFixed,
  author={Franks, Brody}, title={Results at every sufficiently large fixed arity},
  titleaddon={The Information Inequality Problem Is Undecidable},
  date={2026-12-06},
  howpublished={Lean file \href{https://github.com/brofranks/math/blob/038bfc42fad22190f458a4e66233c69429cdc0ef/information-inequalities/IIP/Fixed/Results.lean}{IIP/Fixed/Results.lean} of the GitHub repository brofranks/math at commit 038bfc42}
}

@article{GoodearlHandelman,
  author={Goodearl, K. R. and Handelman, D.}, title={Rank functions and {$K_0$} of regular rings},
  journaltitle={Journal of Pure and Applied Algebra}, date={1976},
  volume={7}, number={2}, pages={195--216}, doi={10.1016/0022-4049(76)90032-3}
}

@online{HungLi,
  author={Hung, Tsz Fun and Li, Hanfeng}, title={Malcolmson semigroups},
  date={2023-02-16}, eprinttype={arxiv}, eprint={2201.01432v4}
}

@article{JaikinBase,
  author={Jaikin-Zapirain, Andrei},
  title={The base change in the {Atiyah} and the {Lück} approximation conjectures},
  journaltitle={Geometric and Functional Analysis}, date={2019},
  volume={29}, number={2}, pages={464--538}, doi={10.1007/s00039-019-00487-3},
  url={https://matematicas.uam.es/~andrei.jaikin/preprints/sac.pdf},
  note={Page numbers refer to the author's manuscript of February 2019}
}

@online{JaikinLopez2020,
  author={Jaikin-Zapirain, Andrei and López-Álvarez, Diego},
  title={On the space of {Sylvester} matrix rank functions},
  date={2020-12-31}, eprinttype={arxiv}, eprint={2012.15844v1}
}

@online{JaikinLopezOneRelator,
  author={Jaikin-Zapirain, Andrei and López-Álvarez, Diego},
  title={The strong {Atiyah} and {Lück} approximation conjectures for one-relator groups},
  date={2019-11-11}, eprinttype={arxiv}, eprint={1810.12135v4}
}

@incollection{JaikinSurvey,
  author={Jaikin-Zapirain, Andrei},
  title={{$L^2$}-Betti Numbers and Their Analogues in Positive Characteristic},
  booktitle={Groups St Andrews 2017 in Birmingham},
  series={London Mathematical Society Lecture Note Series}, number={455},
  publisher={Cambridge University Press}, location={Cambridge},
  date={2019}, pages={346--405}, url={https://andreijaikin.wordpress.com/wp-content/uploads/2024/05/surveyl2.pdf},
  note={Page numbers refer to the author's manuscript}
}

@online{LiExtended,
  author={Li, Hanfeng}, title={Bivariant and extended {Sylvester} rank functions},
  date={2020-07-20}, eprinttype={arxiv}, eprint={1901.07158v2}
}

@online{LiuZhang,
  author={Liu, Zhichao and Zhang, Tao}, title={The space of dimension functions on a {$C^*$}-algebra},
  date={2026-12-22}, eprinttype={arxiv}, eprint={2611.12518v2}
}

@thesis{Lopez2021,
  author={López-Álvarez, Diego},
  title={{Sylvester} rank functions, epic division rings and the strong {Atiyah} conjecture for locally indicable groups},
  type={PhD thesis}, institution={Universidad Autónoma de Madrid},
  location={Madrid}, date={2021}, url={https://www.icmat.es/Thesis/2021/Tesis_Diego_Lopez_Alvarez.pdf}
}

@online{SunRank,
  author={Sun, Hua}, title={Linear Rank Cones Are Not Polyhedral},
  date={2026-12-04}, eprinttype={arxiv}, eprint={2612.07556v1}
}

@misc{Yin0982,
  author={{Yin}}, title={Greatest {Sylvester} ranks on coproducts over an arbitrary ring},
  date={2026-12-20},
  howpublished={Claim A0982, version~1, \href{https://github.com/vtejdn/yin-math-research/blob/0692816980afc35994ca5005e212a2985bcc25a4/mathematics/claims/Yin_C_A0982_v1.md}{GitHub repository vtejdn/yin-math-research} at commit 06928169}
}

@misc{Yin0662,
  author={{Yin}}, title={The rank condition and {Sylvester} matrix ranks on a single ring},
  date={2026-12-15},
  howpublished={Claim A0662, version~1, \href{https://github.com/vtejdn/yin-math-research/blob/775770e90e2a34de89736a3b65dab80b2904fa4b/mathematics/claims/Yin_C_A0662_v1.md}{GitHub repository vtejdn/yin-math-research} at commit 775770e9}
}

@misc{Yin1041,
  author={{Yin}}, title={The joint measure from the minimal ranks below a given rank},
  date={2026-12-20},
  howpublished={Claim A1041, version~1, \href{https://github.com/vtejdn/yin-math-research/blob/e9fd2ef25775033a74ce9185dcf5c17c92a43e49/mathematics/claims/Yin_C_A1041_v1.md}{GitHub repository vtejdn/yin-math-research} at commit e9fd2ef2}
}

@misc{Yin1040,
  author={{Yin}}, title={Rank comparison through a ring epimorphism and a dense extension},
  date={2026-12-20},
  howpublished={Claim A1040, version~1, \href{https://github.com/vtejdn/yin-math-research/blob/e9fd2ef25775033a74ce9185dcf5c17c92a43e49/mathematics/claims/Yin_C_A1040_v1.md}{GitHub repository vtejdn/yin-math-research} at commit e9fd2ef2}
}

@article{Westreich1991,
  author={Westreich, Sara}, title={On {Sylvester} rank functions},
  journaltitle={Journal of the London Mathematical Society. Second Series}, date={1991},
  volume={43}, number={2}, pages={199--214}, doi={10.1112/jlms/s2-43.2.199}
}

@article{Gardner1975,
  author={Gardner, B. J.}, title={Epimorphisms of regular rings},
  journaltitle={Commentationes Mathematicae Universitatis Carolinae}, date={1975},
  volume={16}, number={1}, pages={151--160}, url={http://dml.cz/dmlcz/105613}
}

@online{BakerRank,
  author={Baker, Dakota Charles},
  title={Linear rank inequalities are undecidable over all fields simultaneously},
  date={2026-12-22}, version={2}, organization={Zenodo}, doi={10.5281/zenodo.25553761}
}

\appendix
\crefalias{section}{appendix}

\section{A uniform bound for matrix equations}\label{sec:machine}


Baker encodes two-counter machines by a robust rank gap for matrix equations, compiles it into five
subspaces and eliminates the intersections, obtaining for each machine a linear rank inequality,
with a number of variables depending on the machine, that holds over every field if the machine
does not halt and fails over every field if it halts \cite[Theorem~1.2, p.~2, and \S\S3--5]{BakerRank}.

For an upper semicomputable $\alpha\in[0,1]$ we build a finite list of equations in square
variables with distinguished $P,Z$ such that every assignment in a ranked ring satisfies
$\alpha r(P)\le2r(Z)+K\delta$, $\delta$ the sum of the ranks of the residuals
(\cref{prop:uniform}), while finite matrices over fields of characteristic zero bring
$r(Z)/r(P)$ to $\alpha/2$ with $\delta=1$ (\cref{prop:witness}); \cref{thm:F} uses both. To follow
the output of a counter machine, an add step must place $32$ copies of the old secondary layer and
$32$ copies of the primary layer inside the new secondary layer. Dimensions are those of pp formulas
relative to the rank in use (\cref{lem:dimension}); an identity holds \emph{on} $V$ if it holds for
every solution of $V$ in every module, and $V\le W$ means that $V$ implies $W$.

\subsection{Counter machines}

A \emph{machine} has states $\nset Q$, counters $\nset{k_0}$, a start state, a final state, a test
assigning to each state either nothing (the state is halted) or a counter, and for each state $q$
and $b\in\{0,1\}$ an edge consisting of a target state, a shift in $\{\mathrm{down},\mathrm{stay},
\mathrm{up}\}$ (acting as $a\mapsto a\tm1,a,a+1$) for each counter, and a label in
$\{\mathrm{plain},\mathrm{add},\mathrm{halve},\mathrm{divide}\}$. From a configuration $(q,a)$, $a\in
\N^{k_0}$, at a halted state the configuration is unchanged; otherwise, if $q$ tests counter $i$,
the machine follows the edge $(q,b)$ with $b=0$ if $a_i=0$ and $b=1$ if $a_i>0$, shifting every
counter. The machine is \emph{well formed} if a down shift of counter $i$ occurs only on edges
$(q,1)$ with $q$ testing $i$. The run on $m$ starts at the start state with $a=(m,0,\dots,0)$; let
$l_j$ be the label of the edge used at time $j$, where for the output sequence only a halted state
uses the label of its edge $(q,0)$, and put $(c_j,c'_j)=(32,0),(32,1),(16,0),(1/32,0)$ for $l_j=$
plain, add, halve, divide. The \emph{output} is $w_0=0$, $w_{j+1}=c_jw_j+c'_j32^{j+1}$. The machine
\emph{computes} $(m,T,\beta)$ if its run on $m$ is at a tested state at every time $j<2T+1$ and at
time $2T+1$ is at the final state, halted, with counters $(m,0,\dots,0)$; $w_T=32^T\beta$; for
$0\le j\le T$ every counter at time $2T-j$ is at most $m+j$; the labels at times $T,\dots,2T-1$ are
divide and the label at time $2T$ is plain.

\begin{proposition}\label{prop:machine}
Let $\alpha\le1$ be upper semicomputable. There are a well formed machine with $k_0>0$ counters and
$\beta\colon\N\to\RR$ such that for every $m$ the machine computes $(m,T,\beta_m)$ for some $T$,
$\alpha\le2\beta_m$ and $\beta_m\le1$ for every $m$, and for every $\epsilon>0$ there is $m$ with
$2\beta_m<\alpha+\epsilon$.
\end{proposition}

\begin{proof}
There are primitive recursive $p,k$ with $p\le2^k$, every $p(i)/2^{k(i)}\ge\alpha$ and, for each
$\epsilon>0$, some $p(i)/2^{k(i)}<\alpha+\epsilon$: run a code of $(a_n,b_n)$ boundedly on pairs of
input and time, reading $1$ on timeout, pair with a precision $k$ and round $a/(b+1)$ up to
$\min(2^k,\fl{a2^k/(b+1)}+1)/2^k$, spending half of $\epsilon$ on each approximation.

Compile a loop program with output in register $b$ so that the registers below $b$ are preserved,
using fresh scratch registers above it. Use $b=1,2$ successively to compute $p(m)$ and $k(m)+1$
into registers $1$ and $2$, with $m$ in register $0$; then emit add once per unit of register $1$
and halve once per unit of register $2$, and clear the scratch registers. As plain, add, halve act
on $w_j/32^j$ by $x\mapsto x,x+1,x/2$, this ends with $w_T/32^T=\beta_m=p(m)/2^{k(m)+1}$, so
$\alpha\le2\beta_m\le1$. The states of the machine are the continuation lists of the program and a
halted state. A loop test branches to the continuation at zero and otherwise decrements the tested
register and executes the body with the loop restored in front of the continuation; the set of
continuations is obtained recursively from the finite program syntax, so it is finite. Reserve a
timer outside the program width and increment it at every execution step. At the empty
continuation list the machine tests the timer: divide edges count it down, and at zero a plain edge
leads to the halted final state. Register zero is preserved throughout and the scratch registers are
cleared before the countdown, so at time $2T-j$ only $m$ and the timer $j$ are nonzero. Down shifts
occur only at loop tests and at the timer test, on their positive edges, so the machine is well
formed.
\end{proof}

From now on the machine is well formed with $k_0>0$ counters.

\subsection{The system}\label{sec:system}

Besides the transports, each with a retraction letter, the letters are $U,W$, counters $Y_i$
($i<k_0$), clock letters $Q,Q_0,Q_+,\bar Y,\bar H$, input letters $I,C,S,P$, output letters
$O,Z,O_+,H_O$, a merge letter $G$, and for each side $\sigma\in\{0,1\}$ (primary, secondary) and
state $q$ a region $A_{\sigma,q}$, parts $B_{\sigma,q,0},B_{\sigma,q,1}$ and a test letter
$H_{\sigma,q}$. A \emph{transport} $J$ from $B$ to $A$ with shifts $s_i$ is subject to $J=AJB$,
$UJ=JU$ and $Y_iJ=J\Sigma_iY_i$ for the indicated counters, $\Sigma_i=W,1,U$ for $s_i=$ down, stay, up.
Transports $J_l$ from $B_l$ with retractions $L_l$ are \emph{independent} if $L_lJ_{l'}$ is $B_l$
for $l=l'$ and $0$ otherwise. A family of transports with retractions $L_l$ \emph{covers} the
matrix $B$ if $\sum_lL_lJ_l=B$; the source support imposed on its transports is specified
separately. The system is:
\begin{enumerate}[label=(S\arabic*)]
\item $WU=1$;
\item four transports $J$ from $1$ to $Q_0$ commuting with $U$ (without counters), covering $1$;
$\bar YQ_0=Q_0$, $Q_0=QQ_0$, $Q_+=QQ_+$; two transports $J$ from $1$ to $Q_+$ commuting with $U$,
with $\bar YJ=JU\bar Y$, covering $Q$; and $Q_+=\bar H(\bar Y-1)Q_+$;
\item $I=C+S$; $C^2=C$, $S^2=S$, both commuting with $U$ and $Y_0$; $P=IP$, $Y_0P=P$;
$32$ independent transports from $C$ to $I$ shifting $Y_0$ up; one independent transport from $S$ to
$A_{0,\mathrm{start}}$ with $Y_0$ stay and $Y_iJ=J$ for $i>0$;
\item for every state $q$ testing a counter $i$, the following splitting and guard equations,
imposed separately on each side $\sigma$: $A_{\sigma,q}=B_{\sigma,q,0}+B_{\sigma,q,1}$,
$Y_iB_{\sigma,q,0}=B_{\sigma,q,0}$, $B_{\sigma,q,1}=H_{\sigma,q}(Y_i-1)B_{\sigma,q,1}$, both parts
commuting with $U$ and $Y_i$; and, once for each of its two outgoing edges $(q,b)$, with target
$q'$ and its shift on all counters, the following primary and secondary transport families: $32$
independent transports from $B_{0,q,b}$ to $A_{0,q'}$; into $A_{1,q'}$, an independent family of
$32$ from $B_{1,q,b}$ (plain), of $32$ from $B_{1,q,b}$ and $32$ from $B_{0,q,b}$ (add), of $16$
from $B_{1,q,b}$ (halve), and a cover of $B_{1,q,b}$ by $32$ transports (divide);
\item $O=Z+O_+$, $Y_0Z=Z$, $O_+=H_O(Y_0-1)O_+$, both parts commuting with $U$ and $Y_0$; an
independent pair of transports into $G$, from $O_+$ shifting $Y_0$ down and from
$A_{1,\mathrm{final}}$ with $Y_0$ stay; and a cover of $G$ by $32$ transports from $G$ to $O$
with $Y_0$ stay.
\end{enumerate}
Unused slots, including all equations of untested states, read $0=0$. For an assignment $v$ of
the letters in $\Mn nR$, $R$ a ring with a rank $r$, the \emph{residual} of $x=y$ is
$r(v(y)-v(x))$, and $\delta$ is the sum of the residuals over the indexed list.

For $A$ square and $a\in\N^{k_0}$ the \emph{layer} $\Lambda(A;a)$ is the pp formula
$Ax=x$, $Y_ix=U^{a_i}x$ ($i<k_0$); the \emph{state layer} is $\Lambda_\sigma(q;a)=
\Lambda(A_{\sigma,q};a)$, and the \emph{level} $\Lambda_m(A)$ uses only $Y_0x=U^mx$. For real $\delta$ put
$g(t)=4\cdot2^t(4t+9)\delta+(t+3)\delta$ and $e(t)=64\bigl(g(t)+67\delta+k_0(t+2)\delta\bigr)$.

\subsection{Transport of dimension}

\begin{lemma}\label{lem:transport}
Let $r$ be a rank on a ring $R$, let $A,U,Y_0,\dots,Y_{k-1}\in\Mn nR$, $a\in\N^k$, let $\Lambda$ be
the pp formula $Ax=x$, $Y_ix=U^{a_i}x$ $(i<k)$, and let $\delta,\epsilon\in\RR$.
\begin{enumerate}[label=(\alph*)]
\item Let $V_s$ be pp formulas and $B_s,J_s,L_s\in\Mn nR$ for $s$ in a set with $b$ elements, with
$V_s\le\ker(1-B_s)$, $r(J_s-AJ_sB_s)\le\delta$, $r(B_s-L_sJ_s)\le\delta$,
$r(L_sJ_t)\le\delta$ for $s\ne t$ and $d((Y_i-U^{a_i})J_sV_s)\le\epsilon$. Then $\sum_sd(V_s)\le
d(\Lambda)+\bigl(2b+b(b-1)/2\bigr)\delta+bk\epsilon$.
\item Let $V\le\ker(1-B)$ and $J_t,K_t$ for $t$ in a set with $b$ elements, with
$r(B-\sum_tK_tJ_t)\le\delta$, $r(J_t-AJ_tB)\le\delta$ and $d((Y_i-U^{a_i})J_tV)\le\epsilon$.
Then $d(V)\le\delta+b\bigl(d(\Lambda)+\delta+k\epsilon\bigr)$.
\item Let $v$ assign the letters of the system in $\Mn nR$ with every residual at most
$\delta\ge0$, $U=v(U)$, $W=v(W)$, let $a\in\N$ and $Y,J\in\Mn nR$, with $V\le\ker(Y-U^a)$,
$r(YJ-J\Sigma_sY)\le\delta$ and $r(UJ-JU)\le\delta$ with $\Sigma_s=W,1,U$ for $s=$ down, stay, up,
and $a\ge1$ if $s=$ down. Then $d((Y-U^{s(a)})JV)\le(a+2)\delta$, where $s(a)=a\tm1,a,a+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use $d(V')\le d(V'\cap\ker F)+d(FV')$, $d((F+F')V')\le d(FV')+d(F'V')$ and
$d(FF'V')\le d(F'V')\le r(F')$ (\cref{lem:dimension}). On $V_s$ and on $V$ we have $B_sx=x$ and
$Bx=x$, so there $1-L_sJ_s=B_s-L_sJ_s$, $(1-A)J_s=J_s-AJ_sB_s$ and $(1-A)J_t=J_t-AJ_tB$.

(a) Order the index set, put $W_s=\sum_{t<s}J_tV_t$, and let $V'_s$ be the pp formula of the
$x\in V_s$ with $J_sx\in W_s$. Then $W_s\cap J_sV_s=J_sV'_s$, and $J_s$ has the same kernel on
$V_s$ and on $V'_s$, so by modularity adjoining $J_sV_s$ to $W_s$ increases the dimension by
$d(V_s)-d(V'_s)$. On $V'_s$, $x=(1-L_sJ_s)x+L_sJ_sx$ with $L_sJ_sx\in\sum_{t<s}L_sJ_tV_t$, so
$d(V'_s)\le\delta+\sum_{t<s}r(L_sJ_t)$, at most $\delta$ times one more than the number of $t<s$.
For $W=\sum_sJ_sV_s$ this gives $\sum_sd(V_s)\le d(W)+(b+b(b-1)/2)\delta$. The part of $W$ on which $(1-A)x=0$ and
$(Y_i-U^{a_i})x=0$ for all $i$ lies in $\Lambda$, and $(1-A)W$, $(Y_i-U^{a_i})W$ are sums of the
images of the $V_s$ under $J_s-AJ_sB_s$ and $(Y_i-U^{a_i})J_s$, so
\[
d(W)\le d(\Lambda)+\sum_sr(J_s-AJ_sB_s)+\sum_{s,i}d((Y_i-U^{a_i})J_sV_s)\le d(\Lambda)+b\delta+bk\epsilon .
\]
Together, $\sum_sd(V_s)\le d(\Lambda)+(2b+b(b-1)/2)\delta+bk\epsilon$.
(b) On $V$, $x=(B-\sum_tK_tJ_t)x+\sum_tK_tJ_tx$, so $d(V)\le\delta+\sum_td(J_tV)$, and as in (a)
$d(J_tV)\le d(\Lambda)+r(J_t-AJ_tB)+\sum_id((Y_i-U^{a_i})J_tV)\le d(\Lambda)+\delta+k\epsilon$.
(c) As $U^aJ-JU^a=\sum_{j<a}U^j(UJ-JU)U^{a-1-j}$, on $V$ the
three cases are $(YJ-JY)-(U^aJ-JU^a)$, $(YJ-JUY)-(U^{a+1}J-JU^{a+1})$ and, for $a=c+1$,
$(YJ-JWY)+J(WU-1)U^c-(U^cJ-JU^c)$.
\end{proof}

\begin{lemma}\label{lem:clock}
Let $v$ assign the letters of the system in $\Mn nR$ with every residual at most $\delta\ge0$,
letters denoting their values. Then $d(\ker(U^h-1))\le(4\cdot2^h(4h+9)-12h-11)\delta$ for every
$h>0$. If
$q$ tests counter $i$, $a\in\N^{k_0}$ and $b=0$ for $a_i=0$, $b=1$ for $a_i>0$, then
$d(\Lambda_\sigma(q;a))\le d(\Lambda_\sigma(q;a)\cap\ker(1-B_{\sigma,q,b}))+g(a_i)$.
\end{lemma}

\begin{proof}
Let $f_j=d(\ker(U^h-1)\cap\ker(1-P_j)\cap\ker(\bar Y-U^j))$, $P_0=Q_0$, $P_j=Q_+$ for $0<j\le h$.
On $\ker(U^h-1)$ each clock transport costs $h\delta$ for periodicity; a start costs $\delta$ for
support and $2\delta$ for $(\bar Y-1)J=(\bar Y-1)(1-Q_0)J+(\bar YQ_0-Q_0)J$, a step $\delta$ for
support and $(h+1)\delta$ for $\bar YJ-JU\bar Y$ and the commutators. With the covers and
$x=(P_j-QP_j)x+Qx$ this gives
\[
 d(\ker(U^h-1))\le4f_0+(4h+21)\delta,\qquad f_j\le2f_{j+1}+(4h+8)\delta\ (j<h),\qquad f_h\le\delta,
\]
the last since $x=(Q_+-\bar H(\bar Y-1)Q_+)x$ when $\bar Yx=U^hx=x$. With $D=(4h+8)\delta$,
iterating $f_j+D\le2(f_{j+1}+D)$ gives $f_0+D\le2^h(f_h+D)\le2^h(4h+9)\delta$, hence
\[
d(\ker(U^h-1))\le4f_0+(4h+21)\delta\le4\cdot2^h(4h+9)\delta-4D+(4h+21)\delta
=(4\cdot2^h(4h+9)-12h-11)\delta .
\]
For the second claim, on $V=\Lambda_\sigma(q;a)$ the split costs $\delta$ beyond
$d(B_{\sigma,q,1-b}V)$, and $d((Y_i-U^{a_i})BV)\le(a_i+1)\delta$ for both parts $B$. If $a_i=0$, the
positive test gives $d(B_{\sigma,q,1}V)\le2\delta$, so the direct guard bound is
$3\delta\le g(0)$. If $a_i>0$, the zero test puts $B_{\sigma,q,0}V$ into $\ker(U^{a_i}-1)$ up to
$(a_i+2)\delta$, and the first claim, used only for positive exponents, gives the bound
$\delta+(a_i+2)\delta+(4\cdot2^{a_i}(4a_i+9)-12a_i-11)\delta\le g(a_i)$.
\end{proof}

\subsection{The uniform bound}

\begin{lemma}\label{lem:run}
Let $R$ be a ring with a rank $r$ and $v$ an assignment of the letters in $\Mn nR$ with every residual
at most $\delta\ge0$.
\begin{enumerate}[label=(\alph*)]
\item Let $a\in\N^{k_0}$ and $j,t\in\N$, let the run from $(\mathrm{start},a)$ be at a tested state at
time $j$ with all counters at most $t$, let $x_j,y_j$ and $x_{j+1},y_{j+1}$ be the dimensions of the
primary and secondary state layers of its configurations at times $j$ and $j+1$, and let $(c_j,c'_j)$
belong to the label of the edge used at time $j$. Then
\[
32x_j\le x_{j+1}+e(t),\qquad c_jy_j+32c'_jx_j\le y_{j+1}+e(t).
\]
\item If the machine computes $(m,T,\beta)$ and $\beta\le1$, then $\beta x^*_m\le z^*_m+11e(m)$, where
$x^*_m=d(\Lambda_0(\mathrm{start};m,0,\dots,0))$ and $z^*_m=d(\Lambda_1(\mathrm{final};m,0,\dots,0))/32$.
\item With $p_m=d(\Lambda_m(I))$, $s_m=d(\Lambda_m(I)\cap\ker(1-S))$ and $o_m=d(\Lambda_m(O))$, for every
$m\in\N$
\[
\begin{aligned}
 r(P)&\le p_0+2\delta, & o_0&\le r(Z)+3\delta, & s_m&\le x^*_m+4\delta+k_0(m+2)\delta,\\
 p_m&\le s_m+p_{m+1}/32+(2m+40)\delta, && & o_{m+1}/32+z^*_m&\le o_m+g(m+1)+(2m+6)\delta.
\end{aligned}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Expanding gives $0\le e(t)$ and $e(t+1)\le4e(t)$.

(a) Indeed, \cref{lem:clock} restricts each source layer to its correct part at cost $g(t)$, the
copies of \cref{sec:system} form one independent family of $b\le64$ transports into the next layer,
and \cref{lem:transport}(c) bounds their counter errors by $\epsilon=(t+2)\delta$ (well formedness
gives $a_i\ge1$ on a down shift); \cref{lem:transport}(a) costs
$(2b+b(b-1)/2)\delta+bk_0\epsilon\le64(67\delta+k_0\epsilon)$. For divide, \cref{lem:transport}(b) with
the cover by $32$ transports gives $y_j/32\le y_{j+1}+e(t)$.

(b) Let $x_j,y_j$ be as in (a) for the run on $m$, and $E_j=e(m+j)$; counters at time $j$ are at
most $m+j$. By induction on $j\le T$,
\[
 32^j(x_0-E_0)+E_j\le x_j,\qquad w_j(x_0-E_0)+E_j\le y_j+32^jE_0 .
\]
For the first multiply by $32$ and use $E_{j+1}\le4E_j$. For the second multiply the old estimate
by $c_j$ and add $32c'_j$ times the first; the spare $(32-c_j)32^jE_0+(c_j+32c'_j-1)E_j$ covers
$E_{j+1}$ in each of the four cases since $E_j\le32^jE_0$. Put $z_j=y_{2T-j}$. The divide steps
at times $2T-j-1$ give $z_{j+1}/32\le z_j+E_{j+1}$, hence $z_T+8E_T\le32^T(z_0+8E_0)$ by induction,
and the plain exit gives $32z_0\le y_{2T+1}+E_0$. Substituting $z_T=y_T$ and $w_T=32^T\beta$
into the second estimate at $j=T$ and dividing by $32^T$ yields $\beta(x_0-E_0)\le z_0+9E_0$, and
$\beta\le1$ gives $\beta x_0\le z_0+10E_0\le y_{2T+1}/32+11e(m)=z^*_m+11e(m)$.

(c) The first two use $P=IP$, $Y_0P=P$, and the split of $O$, bounding $O_+$ as in the case $a_i=0$
of the proof of \cref{lem:clock}; the third is \cref{lem:transport}(a) for the entry, one copy. For
$p_m$ decompose by the stop projection: on $\Lambda_m(I)$, $x=Cx+Sx+(I-C-S)x$, so the part on
which $Cx=0$ lies in $\ker(1-S)$ up to the split error $\delta$, and
$p_m\le s_m+\delta+d(C\Lambda_m(I))$. The image of $C$ lies in the level of $C$ up to $(m+2)\delta$,
and the $32$ independent transports from $C$ shifting $Y_0$ up carry $32$ copies of that level into
$\Lambda_{m+1}(I)$ at cost at most $32(35+m+2)\delta$ by \cref{lem:transport}(a); dividing by $32$ gives
the fourth estimate. For $o_{m+1}$ impose the positive test as in the case $a_i>0$ of the proof of
\cref{lem:clock}, at cost $g(m+1)$. The independent pair into $G$ and the cover of $G$
(\cref{lem:transport}(a),(b), with counter errors $(m+3)\delta$ and $(m+2)\delta$) give
\[
d(\Lambda_{m+1}(O_+))+32z^*_m\le d(\Lambda_m(G))+2(5+m+3)\delta,\qquad
d(\Lambda_m(G))\le\delta+32o_m+32(m+3)\delta ,
\]
and adding them and dividing by $32$,
\[
\frac{o_{m+1}}{32}+z^*_m\le o_m+g(m+1)+\frac{2(5+m+3)+1+32(m+3)}{32}\,\delta\le o_m+g(m+1)+(2m+6)\delta .
\]
\end{proof}

\begin{proposition}\label{prop:uniform}
Let $\alpha\in[0,1]$ and $\beta\colon\N\to\RR$ with $\alpha\le2\beta_m$, $\beta_m\le1$, and such that
the machine computes $(m,T,\beta_m)$ for some $T$, for every $m$. Let $R$ be a ring with a rank $r$
and $v$ an assignment of the letters in $\Mn nR$ with every residual at most $\delta\ge0$. Then
\[
 \alpha\,r(P)\le2r(Z)+\tfrac{69}{7}\cdot11\cdot64(106+2k_0)\delta .
\]
In particular this holds, for every ring of $u$, every rank and every $n$, with $\delta$ the sum of
the residuals.
\end{proposition}

\begin{proof}
Put $\bar e_m=11e(m)$. By \cref{lem:run}, $\bar e_{m+1}\le4\bar e_m$ and every error in \cref{lem:run}(b),(c)
is at most $\bar e_m$, and $\beta_mx^*_m\le z^*_m+\bar e_m$. By $\alpha\le2\beta_m$ and $0\le\alpha\le1$,
$f_m=\alpha p_m-2o_m\le n$ satisfies $f_m\le f_{m+1}/32+6\bar e_m$, the four errors of $p_m$,
$s_m$, $\beta_mx^*_m$ and $o_m$ entering with factors at most $1,1,2,2$; hence
$f_m-\frac{48}7\bar e_m\le(f_{m+1}-\frac{48}7\bar e_{m+1})/32$, and the supremum of
$f_m-\frac{48}7\bar e_m$ is at most its $32$nd part, so $f_0\le\frac{48}7\bar e_0$. The endpoints
add $3\bar e_0$, and
$\bar e_0=11\cdot64(106+2k_0)\delta$ as $g(0)=39\delta$. The last sentence holds as each residual
is at most their sum.
\end{proof}

\subsection{Finite witnesses}

\begin{proposition}\label{prop:witness}
Let the machine compute $(m,T,\beta)$, let $C\in\RR$ and let $F$ be a field of characteristic zero.
There are $n$ and an assignment of the letters in $\Mn nF$ such that, for the ordinary rank $\rk_F$,
$\rk_F(P)>C$, $\rk_F(Z)=\beta\rk_F(P)$ and the sum of the residuals is $1$.
\end{proposition}

\begin{proof}
Let $t=2T+1$ and $\kappa=\max(0,2T-2)$. Since $32^{j-1}w_{j+1}=32c_j\cdot32^{j-2}w_j+c'_j32^{2j}$ and
$w_1=32c'_0$, the numbers $32^{j-2}w_j$ with $j\ge1$ are natural; with $w_T=32^T\beta$,
$w_{2T-i}=32^i\beta$ for $i\le T$ and $w_t=32\beta$, this gives $32^{\kappa}\beta\in\N$ and
$32^{\kappa}w_j\in\N$ for $j\le t$. For a natural number $c>C$ put $a=32^{\kappa}c$ and $b=\beta a$. The multiplicities $32^{j+m}a$ and $32^ma\,w_j$ of the two sides at times $j\le t$ are
natural and obey the copy rules.

Number coordinates from zero and use disjoint blocks of coordinates as follows, padded by unused
coordinates to $n=2^{H+1}$, where $H$ is the total size of the blocks; a block is assigned a vector of counter values.
\begin{center}
\begin{tabular}{llll}
\toprule
block & range & size & assigned values\\
\midrule
primary side at time $j$ & $j\le t$ & $32^{j+m}a$ & counters of the run at time $j$\\
secondary side at time $j$ & $j\le t$ & $32^ma\,w_j$ & counters of the run at time $j$\\
input at level $i$ & $i\le m$ & $32^ia$ & $(i,0,\dots,0)$\\
output at level $i$ & $i\le m$ & $32^ib$ & $(i,0,\dots,0)$\\
merge at level $i$ & $i\le m$ & $32^{i+1}b$ & $(i,0,\dots,0)$\\
\bottomrule
\end{tabular}
\end{center}
Put $U=2$, $W=1/2$, and let $Y_i$ be diagonal with entry $2^{v_i}$ on a block with assigned values
$v$. Regions, parts and the projections are diagonal: $A_{\sigma,q}$ selects the blocks of side
$\sigma$ at the times when the run is at $q$, and $B_{\sigma,q,b}$ those among them on which the
tested counter is zero ($b=0$) or positive ($b=1$); the input projections $I,C,S,P$ select all
input blocks, the levels below $m$, level $m$ and level zero; the output projections $O,Z,O_+$
select all output blocks, level zero and the positive levels; $G$ selects all merge blocks. A test
letter is diagonal with entry $(2^e-1)^{-1}$ where its tested exponent $e$ is positive
(characteristic zero) and $0$ where $e=0$.

A family of $d$ copies sends offset $j$ of copy $l$ to $dj+l$, behind the secondary block for the
primary copies of add; divide and the cover of $G$ use residue and quotient modulo $32$. The merge
transports send output level $i+1$ to merge level $i$ and the final secondary block to merge level
$m$, preserving offsets; these destinations are disjoint. All columns of a transport outside its
source vanish, and retractions are transposes, exact by division with remainder.

For the clock set $\operatorname{depth}(0)=0$ and $\operatorname{depth}(i)=1+\operatorname{depth}
(\fl{i/2})$ for $i>0$. Put $Q=1$, let $Q_0$ and $Q_+$ select the coordinates $i\ge2^H$ and $i<2^H$,
let $\bar Y$ be diagonal with entry $2^{H+1-\operatorname{depth}(i)}$ at $i$ and $\bar H$ the test
inverse of this exponent; the start with index $i\bmod4$ sends coordinate $i$ to $2^H+\fl{i/4}$,
and the step with index $i\bmod2$ sends coordinate $i\ne0$ to $\fl{i/2}$. Only the step cover fails, at coordinate $0$, with residual $1$.
Then $\rk_F(P)=a>C$ and $\rk_F(Z)=b$.
\end{proof}

\section{From equations to linear rank forms}\label{sec:decode}


This appendix proves the two estimates on linear rank forms used for \cref{thm:F}: exact
evaluation (\cref{lem:exact}) and decoding in one corner (\cref{prop:decoding,cor:reevaluation}).
Throughout, $d$ is the pp dimension of \cref{lem:dimension} and $\im A$ is the pp formula
$\exists z\colon x=Az$, so that $d(\im A)=r(A)$.

\subsection{Circuits and their forms}\label{sec:circuit}

A \emph{circuit} has a finite set of \emph{names}, among them $1$, and finite lists of
\emph{multiplication gates} and \emph{addition gates}, triples $(a,b,c)$ of names read as
$x_c=x_bx_a$ and $x_c=x_a+x_b$. Its \emph{labels} are the \emph{axes} $D_0,D_1,D_2$, the
\emph{graphs} $G_p(a)$ for $p\in\{0,1,2\}$ and names $a$, from $D_{\sigma(p)}$ to $D_{\tau(p)}$ with
$(\sigma,\tau)(p)=(0,1),(1,2),(0,2)$, and an \emph{adder} $K_g$ for every addition gate $g$. They are
enumerated by $\nset N$ by a fixed bijection; juxtaposition denotes union and $\Omega$ the set of
all labels. For a profile $h$ of arity $N$ put
\[
\Hc XY=h(XY)-h(Y),\qquad \Ic XY=h(X)+h(Y)-h(XY),\qquad \Cc XZE=\Hc XZ+\Ic XE+\Hc Z{XE};
\]
these are values of integer forms, nonnegative at polymatroids. Let $R_a=\Hc{G_0(a)}{D_0}$ for
every name $a$, and let $\Delta$ be the sum, with multiplicity, of:
\begin{enumerate}[label=(\alph*)]
\item $\Ic{D_0}{D_1}+\Ic{D_0D_1}{D_2}+\Hc{\Omega}{D_0D_1D_2}$;
\item $\Cc{G_p(a)}{D_{\sigma(p)}D_{\tau(p)}}{D_{\tau(p)}}$ for all $p$ and $a$, and
$\Cc{G_p(1)}{D_{\sigma(p)}D_{\tau(p)}}{D_{\sigma(p)}}$ for all $p$;
\item $\Hc{G_2(c)}{G_0(a)G_1(b)}$ for every multiplication gate $(a,b,c)$ and for
$(a,b,c)=(a,1,a)$ and $(1,a,a)$, for every name $a$;
\item $\Cc{K}{\Omega}{D_1D_2}+\Hc{K}{G_0(a)D_2}+\Hc{K}{G_2(b)D_1}+\Hc{K}{G_2(c)G_1(1)}$ for
every addition gate $g=(a,b,c)$, where $K=K_g$.
\end{enumerate}

Ring expressions in a set $\iota$ of variables are built from the variables, $1$ and $0$ by $-t$,
$s+t$ and $st$, and $t(v)$ is the value at $v\colon\iota\to S$. For a finite list
$E=((s_j,t_j))_{j<k}$ of equations, the \emph{support} consists of $1$, $0$ and the subterms of all
$s_j,t_j$. The circuit $C(E)$ has the support as names, $1$ being the expression $1$, for every name $u$ the multiplication gate
$(t,s,u)$ if $u=st$ and $(1,1,1)$ otherwise and the addition gate $(s,t,u)$ if $u=s+t$, $(s,u,0)$ if
$u=-s$ and $(0,0,0)$ otherwise, and the further multiplication gates $(s_j,1,t_j)$, $j<k$.

For matrices $x_a\in\Mn nR$ indexed by the names, the \emph{configuration} of $x$ gives every label
a block column $(P,Q,S)\in\RM R{3n}n$, blocks listed from the top: $(\I n,0,0)$, $(0,\I n,0)$,
$(0,0,\I n)$ to $D_0,D_1,D_2$, $(\I n,-x_a,0)$, $(0,\I n,-x_a)$, $(\I n,0,-x_a)$ to
$G_0(a),G_1(a),G_2(a)$, and $(\I n,-x_a,-x_b)$ to the adder of $(a,b,c)$. For a rank $r$ on $R$
its profile is $\prof rL$ for these $N$ blocks $L$.

\begin{lemma}\label{lem:exact}
Let $E=((s_j,t_j))_{j<k}$ be a finite list of equations between ring expressions in a set $\iota$
of variables, $R$ a ring, $r$ a rank on $R$, $n\in\N$ and $v\colon\iota\to\Mn nR$, and let $h$ be
the profile of the configuration of $(u(v))_u$, $u$ in the support of $E$, for the circuit $C(E)$.
Then
\[
\Delta(h)=\sum_{j<k}r\bigl(t_j(v)-s_j(v)\bigr),\qquad R_u(h)=r(u(v))\ \text{ for every $u$ in the support of $E$.}
\]
\end{lemma}

\begin{proof}
Write $x_u=u(v)$, so $x_1=\I n$, and $L_l$ for the block of $l$. By \cref{lem:dimension}, $h(S)$ is
the dimension of $\sum_{l\in S}\im L_l$, and a concatenation $P$ of $q$ blocks has
$r(P)=qn-d(\ker P)$. The axes span $R^{3n}$ and form a direct sum. Each graph is a complement of
its target axis in the sum of its two axes, and each identity graph is also a complement of its
source axis. Each adder is a complement of $D_1+D_2$ in the full space and is contained in both
$G_0(a)+D_2$ and $G_2(b)+D_1$. These identities make (a), (b) and the first three terms of (d)
vanish. The kernels of
$[L_{G_0(a)}\ L_{G_1(b)}\ L_{G_2(c)}]$, $[L_{K_g}\ L_{G_2(c)}\ L_{G_1(1)}]$ and
$[L_{G_0(a)}\ L_{D_0}]$ are the vectors $(u,x_au,-u)$, $(u,-u,x_au)$ and $(u,-u)$ with $Yu=0$, for
$Y=x_c-x_bx_a$, $x_c-x_a-x_b$ and $x_a$; they have dimension $n-r(Y)$. Hence $R_a(h)=r(x_a)$ and
$\Delta(h)$ is the sum of these $r(Y)$ over the gates. The gates of names and the identity families
give $0$, and $(s_j,1,t_j)$ gives $r(t_j(v)-s_j(v))$.
\end{proof}

\subsection{Decoding in one corner}

\begin{proposition}\label{prop:decoding}
Let $C$ be a circuit with labels enumerated by $\nset N$, $U$ a von Neumann regular ring, $r$ a
rank on $U$, $m\in\N$ and $e_l\in\Mn mU$ an idempotent for every label $l$, and let $h=\prof re$ and
$D=\Delta(h)$. There are $p\in\Mn mU$ and $x_a\in\Mn mU$ for every name $a$ with $p^2=p$, $x_1=p$
and $px_a=x_a=x_ap$ for every $a$, such that $r(x_c-x_bx_a)\le284D$ for every multiplication gate
$(a,b,c)$, $r(x_c-x_a-x_b)\le284D$ for every addition gate $(a,b,c)$, and
$\abs{R_a(h)-r(x_a)}\le284D$ for every name $a$.
\end{proposition}

Sun states a rounding estimate of this kind for twenty subspaces over a field: moving each by at
most an absolute constant times the penalty reaches penalty zero \cite[Lemma~8, p.~20]{SunRank}.

\begin{proof}
We write $l$ also for the pp formula $\im e_l$; then $h(S)=d(\sum_{l\in S}l)$ by
\cref{lem:dimension}, $h$ is a polymatroid by \cref{prop:model}(a), and every summand of $\Delta$ is nonnegative and at most $D$. For arbitrary pp subgroups we use the same notation $\Hc XY$, $\Ic XY$, $\Cc XZE$, with $h(X)$ replaced by $d(X)$ and juxtaposition read as subgroup sum. Every pp formula $\varphi$ is $\im f$ for an idempotent $f$: if $\varphi$ is $\exists
y\colon Ax+By=0$, choose $BB'B=B$ and $KK'K=K$ for $K=(1-BB')A$ (\cref{lem:facts}(ii)); then
$\varphi$ holds exactly when $Kx=0$, with witness $y=-B'Ax$, that is when $x\in\im(1-K'K)$.

\emph{Axes.} Choose idempotents $i,j,s$ with images $D_0\cap D_1$, $(D_0+D_1)\cap D_2$ and
$D_0+D_1+D_2$, and put $q_1=e_{D_1}-ie_{D_1}$, $q_2=e_{D_2}-je_{D_2}$. As $e_{D_1}i=i$, $q_1$ is
idempotent with $q_1i=0$ and $r(q_1)=r(e_{D_1})-r(i)$, and likewise for $q_2$. If
$e_{D_0}a+q_1b+q_2c+(1-s)w=0$ then each term vanishes: $(1-s)w$ lies in $\im s\cap\im(1-s)=0$,
then $q_2c\in\im j$ and $q_2j=0$ give $q_2c=0$, then $q_1b\in\im i$ gives $q_1b=0$. Since every
vector of $\im s$ has such a decomposition, $s=e_{D_0}A+q_1B+q_2C$ for some matrices, and
uniqueness applied to $1=e_{D_0}A+q_1B+q_2C+(1-s)$ shows that $p_0=e_{D_0}A$, $p_1=q_1B$,
$p_2=q_2C$ are pairwise orthogonal idempotents with $\im p_0=D_0$, $\im p_k\subseteq D_k$,
$q_1=p_1q_1=q_1Bq_1$ and $q_2=q_2Cq_2$, so that $r(p_1)=r(q_1)$ and $r(p_2)=r(q_2)$. Hence the losses $\delta_k=d(D_k)-r(p_k)$ are $0$,
$d(D_0\cap D_1)=\Ic{D_0}{D_1}$ and $d((D_0+D_1)\cap D_2)=\Ic{D_0D_1}{D_2}$, all at most $D$.

\emph{Partial graphs.} Let $p_s,p_t$ be orthogonal idempotents, $S=\im p_s$, $L=\im p_t$, let
$D_s\supseteq S$ and $D_t\supseteq L$ be pp formulas with losses $\delta_s=d(D_s)-r(p_s)$,
$\delta_t=d(D_t)-r(p_t)$, $Z=D_s+D_t$, and let $G=\im g$ be a label and $\kappa=\Cc GZ{D_t}$.
Choose $Q$ with $p_sgQp_sg=p_sg$ and put $T=p_tgQp_s$ and
$V=S\cap\im(p_sg)\cap\ker((1-p_s-p_t)gQ)$. Then $p_tT=T=Tp_s$, and for $v=p_sgw\in V$ we have
$p_sgQv=v$, hence $gQv=v+Tv\in G$. Since $1-p_s-p_t$ kills $S+L$ and $d(S+L)=r(p_s)+r(p_t)$, its
image of $G$ has dimension at most $\Hc G{SL}\le\Hc GZ+\delta_s+\delta_t$. Projecting by $p_s$
shows $S\cap(G+L)\subseteq\im(p_sg)$, so by \cref{lem:dimension} $d(V)\ge
r(p_s)-\Hc{SL}{GL}-\Hc G{SL}$, and $\Hc{SL}{GL}\le\Hc Z{GD_t}+\delta_t$. The map $1-p_s-p_t$ on
$G\cap\ker p_s$ has zero fibre in $G\cap L\subseteq G\cap D_t$, so $d(G\cap\ker p_s)\le\Ic G{D_t}+\Hc
G{SL}$. With $\epsilon=\kappa+2(\delta_s+\delta_t)$ this gives
\[
r(p_s)-d(V)\le\epsilon,\qquad d(G\cap\ker p_s)\le\epsilon. \tag{P1}
\]
For $G_p(a)$ take $p_{\sigma(p)},p_{\tau(p)},D_{\sigma(p)},D_{\tau(p)}$: then $\kappa\le D$ and
$\epsilon\le5D$; call the result $T_p(a),V_p(a)$. For the adder $K_g$ take $p_0$, the idempotent
$p_1+p_2$ of rank $r(p_1)+r(p_2)$, $D_0$ and $D_1+D_2$: then $\delta_t\le2D$ and, as $K_g\subseteq
\Omega$ and $Z\subseteq\Omega$, $\kappa\le\Cc{K_g}{\Omega}{D_1D_2}+\Hc{\Omega}{D_0D_1D_2}\le2D$; call
the result $T_g,V_g$. In all cases (P1) holds with $\epsilon=8D$, and with $S_k=\im p_k$ it implies:
\begin{enumerate}[label=(P\arabic*),start=2]
\item $d(G)\le r(p_s)+\epsilon$, projecting by $p_s$.
\item $r(T)-\epsilon\le d(G+S)-r(p_s)\le r(T)+2\epsilon$: the map $1+T$ is injective on $V$,
$TV\subseteq L$ meets $S$ in $0$, $TV+S\subseteq G+S$ and $d(TV)\ge r(T)-\epsilon$, while
$(1+T)V+S\subseteq\im T+S$ and $d(G+S)-d((1+T)V+S)\le d(G)-d(V)\le2\epsilon$.
\item If $d(G\cap S)\le\epsilon'$ then $r(T)\ge r(p_s)-\epsilon-\epsilon'$, as $\ker T\cap V\subseteq G\cap S$.
\item Let $T'=T'p_s$ and $V'\subseteq S$ with $v+T'v\in G'$ for $v\in V'$, let $P$ be a matrix ($P=1$ where none is named), and
let $F$ be a pp formula with
\[
(T-T')v\in F\quad\text{for every }v\in X=V\cap V'\cap(1+T)^{-1}G' .
\]
Then
\[
r(P(T-T'))\le c+d(PF),\qquad c=(r(p_s)-d(V))+(r(p_s)-d(V'))+\Hc G{G'} .
\]
Indeed $X$ has codimension at most $c$ in $S$, as $1+T$ is injective on $V$ with image in $G$. On
$S$ restrict $P(T-T')$ to $X$; its image there lies in $PF$, and passage from $X$ to $S$ costs at
most the codimension $c$. Since $T-T'=(T-T')p_s$, this bounds the full rank. We use
$F=G'\cap\im q$ if $q(T-T')=T-T'$, and $F=G'\cap\ker p_s$ if $p_sT=p_sT'=0$; in both cases
$(T-T')v=(v+Tv)-(v+T'v)\in G'$ for $v\in X$.
\item For a partial graph $(T,V,G)$ with source $p_0$ and $p_0T=0$ and one $(T',V',G')$ from $p_1$ to $p_2$,
$d((G+G')\cap S_2)\le d(G)+d(G')-d(V)-d(V')\le4\epsilon$, since $(1+T)V$, $V'$ and $S_2$ have direct
sum (apply $p_0$, then $p_1$), contained in $G+G'+S_2$; here $V'\subseteq G'+S_2$ because
$v'=(1+T')v'-T'v'$ with $T'v'\in S_2$.
\end{enumerate}

\emph{Gate errors.} This argument compares the partial graphs with the gates. It shows
$r(T_2(c)+T_1(b)T_0(a))\le57D$ for the multiplication gates $(a,b,c)$ and for $(a,1,a)$, $(1,a,a)$,
$r(T_2(c)-T_2(b)+T_1(1)T_0(a))\le117D$ for the addition gates $(a,b,c)$,
$r(T_p(1))\ge r(p_{\sigma(p)})-9D$, and $d(D_1)\le d(D_0)+2D$.
For a multiplication gate $(a,b,c)$, also $(a,1,a)$ and $(1,a,a)$,
$1-T_1(b)T_0(a)$ maps $V_0(a)\cap T_0(a)^{-1}V_1(b)$, of codimension at most $2\epsilon$ in $S_0$,
into $G_0(a)+G_1(b)$, so (P5) with $q=p_2$ and (P6) give
$r(T_2(c)+T_1(b)T_0(a))\le7\epsilon+\Hc{G_2(c)}{G_0(a)G_1(b)}\le57D$. For an addition gate $g=(a,b,c)$ and $T=T_g=p_1T+p_2T$,
\[
T_2(c)-T_2(b)+T_1(1)T_0(a)=(p_2T-T_2(b))-(T-p_1T-T_2(c)-T_1(1)p_1T)-T_1(1)(p_1T-T_0(a)).
\]
(P5) with $P=p_1$, $G'=G_0(a)+S_2$, $F=G'\cap\ker p_0$, $d(p_1F)\le d(G_0(a)\cap\ker
p_0)\le\epsilon$ and $\Hc{K_g}{G'}\le\Hc{K_g}{G_0(a)D_2}+\delta_2$ gives
$r(p_1T-T_0(a))\le3\epsilon+\Hc{K_g}{G_0(a)D_2}+D$; symmetrically $r(p_2T-T_2(b))\le3\epsilon+\Hc{K_g}{G_2(b)D_1}+D$.
On $V_g\cap V_2(c)\cap(p_1T)^{-1}V_1(1)$, of codimension at most $3\epsilon$, $1+p_1T+T_2(c)
+T_1(1)p_1T$ maps into $G_2(c)+G_1(1)$, so (P5) with $q=p_2$ and (P6) bound the middle term by
$8\epsilon+\Hc{K_g}{G_2(c)G_1(1)}$. The three conditional terms are summands of (d), so the total
is at most $14\epsilon+3D\le117D$. By (P4) with $\epsilon'=\Ic{G_p(1)}
{D_{\sigma(p)}}\le D$, $r(T_p(1))\ge r(p_{\sigma(p)})-9D$. Finally the two terms (b) of $G_0(1)$
give $d(D_1)\le d(D_0)+2D$: for $E\subseteq Z$, $\Cc GZE\le\kappa$ implies $d(Z)-d(E)\le d(G)+\kappa$
and $d(G)\le d(Z)-d(E)+\kappa$ by modularity.

\emph{One corner.} This argument uses only the four bounds of the gate errors, (P3) and the
step on axes, and constructs $p$ and the $x_a$. Write $X\approx_\beta Y$ for $r(X-Y)\le\beta$; by \cref{lem:facts}(i) and
\ref{ax:mul} this is preserved by multiplication on either side and adds bounds under sums and
chains. Put $A_k(a)=-T_k(a)$, $I_1=A_0(1)$, $I_2=A_1(1)$, choose $I_kB_kI_k=I_k$
(\cref{lem:facts}(ii)) and put $J_1=p_0B_1p_1$, $J_2=p_1B_2p_2$, so that $I_kJ_kI_k=I_k$. If $q$ is
idempotent, $Iq=I$, $qJ=J$ and $IJI=I$, then $JI$ is an idempotent with $qJI=JI$ and $r(JI)=r(I)$,
so $r(q-JI)=r(q)-r(I)$ as in the step on axes; symmetrically $r(q-IJ)=r(q)-r(I)$ if $qI=I$ and
$Jq=J$. With $r(p_0)=d(D_0)$, $r(p_1)\le d(D_1)\le d(D_0)+2D$ and the slope bounds,
\[
p_0\approx_{9D}J_1I_1,\qquad p_1\approx_{11D}I_1J_1,\qquad p_1\approx_{9D}J_2I_2 .
\]
With $\eta=57D$ and $\eta'=117D$ the gate errors read $A_2(a)\approx_\eta I_2A_0(a)$,
$A_2(a)\approx_\eta A_1(a)I_1$, $A_2(c)\approx_\eta A_1(b)A_0(a)$ for multiplication gates and
$A_2(c)\approx_{\eta'}A_2(b)+I_2A_0(a)$ for addition gates. Put $p=p_0$, $x_1=p_0$ and $x_a=J_1A_0(a)$ for $a\ne1$; since
$p_1A_0(a)=A_0(a)=A_0(a)p_0$ and $A_1(a)p_1=A_1(a)$, we get $px_a=x_a=x_ap$ and $x_a\approx_{9D}
J_1A_0(a)$ for all $a$. For a multiplication gate,
\[
J_1A_0(b)J_1A_0(a)\approx_{9D+2\eta}J_1J_2A_1(b)I_1J_1A_0(a)\approx_{11D}J_1J_2A_1(b)A_0(a)
\approx_{2\eta}J_1J_2I_2A_0(c)\approx_{9D}J_1A_0(c),
\]
using $A_0(b)=p_1A_0(b)\approx_{9D}J_2I_2A_0(b)\approx_\eta J_2A_2(b)\approx_\eta J_2A_1(b)I_1$; replacing $J_1A_0(u)$ by $x_u$ for $u=a,b,c$ costs $27D$ by \ref{ax:mul}, so $r(x_c-x_bx_a)\le56D+4\eta=284D$. For an addition gate, $A_0(c)\approx_{9D}J_2I_2A_0(c)
\approx_{2\eta+\eta'}J_2I_2(A_0(a)+A_0(b))\approx_{9D}A_0(a)+A_0(b)$, and multiplying by $J_1$ and
correcting the three names gives $r(x_c-x_a-x_b)\le45D+2\eta+\eta'=276D$. Since $S_0=D_0$,
$R_a(h)=d(G_0(a)+S_0)-r(p_0)$ lies within $2\epsilon$ of $r(T_0(a))=r(A_0(a))$ by (P3); from
$A_0(a)=I_1J_1A_0(a)+(p_1-I_1J_1)A_0(a)$ we get $r(A_0(a))-11D\le r(J_1A_0(a))\le r(A_0(a))$, and
$\abs{r(x_a)-r(J_1A_0(a))}\le9D$, so $\abs{R_a(h)-r(x_a)}\le36D$; all three bounds are at most $284D$.
\end{proof}

For an element $p$ of a ring, $t^p(v)$ is the value of $t$ with $1$ interpreted as $p$, and
the \emph{cost} $c(t)\in\N$ is given by $c(1)=c(i)=0$ for variables $i$, $c(0)=1$,
$c(-t)=c(t)+2$ and $c(s+t)=c(st)=c(s)+c(t)+1$.

\begin{corollary}\label{cor:reevaluation}
Let $E=((s_j,t_j))_{j<k}$ be a finite list of equations between ring expressions in a set $\iota$
of variables, and let $U,r,m,(e_l),h,D$ be as in \cref{prop:decoding} for the circuit $C(E)$. There are
$p\in\Mn mU$ with $p^2=p$ and $v\colon\iota\to\Mn mU$ with $pv_i=v_i=v_ip$ for every $i\in\iota$ such
that $r(t_j^p(v)-s_j^p(v))\le(c(s_j)+c(t_j)+1)\,284D$ for every $j<k$ and
$\abs{R_t(h)-r(t^p(v))}\le(c(t)+1)\,284D$ for every $t$ in the support of $E$.
\end{corollary}

\begin{proof}
Take $p,x$ of \cref{prop:decoding} for $C(E)$, $v_i=x_i$ for variables $i$ in the support and
$v_i=p$ otherwise. By induction $r(t^p(v)-x_t)\le c(t)\,284D$ on the support, using the gates of
the names ($(0,0,0)$ gives $r(x_0)\le284D$), subadditivity and
$s^pt^p-x_sx_t=(s^p-x_s)t^p+x_s(t^p-x_t)$. The gate $(s_j,1,t_j)$ and $px_{s_j}=x_{s_j}$ give the
equations, \cref{prop:decoding} the readouts.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them; the first component of each path names the library of the file, as explained
below. In every row, a path such as
\path{Mathlib/LinearAlgebra/InvariantBasisNumber.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{papers/P0062/lean/lake-manifest.json} and \path{papers/P0062/lean-forms/lake-manifest.json}.

A path such as \texttt{B0177/Statements/Main.lean} denotes the file
\path{batches/B0177/B0177/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0177}, and the names in it are relative to the namespace \texttt{B0177}. A path such as
\texttt{B0179/Statements/Main.lean} denotes the file \path{batches/B0179/B0179/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the tag
\texttt{B0179}, and the names in it are relative to the namespace \texttt{B0179}. A path such as
\texttt{P0062/Theorems.lean} denotes the file \path{papers/P0062/lean/P0062/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0062}. A path such as
\texttt{P0062Forms/Theorems.lean} denotes the file
\path{papers/P0062/lean-forms/P0062Forms/Theorems.lean} of \cite{li2026math}, and the names in it
are relative to the namespace \texttt{P0062Forms}.

Batch \texttt{B0179} contains, in its directory \texttt{batches/B0179/B0177}, declared in its
lakefile as a second library \texttt{B0177}, copies of the $48$ files of batch \texttt{B0177} that
the files of \texttt{batches/B0179/B0179} import directly or indirectly; at commit
\texttt{\StrLeft{\revB}{8}} each of them is equal byte for byte to the file of the same path in
\texttt{batches/B0177/B0177} at commit \texttt{\StrLeft{\rev}{8}}. A path beginning with
\texttt{B0177/} therefore denotes the same declarations in both batches, and the copies are not
listed separately. The project \texttt{papers/P0062/lean} requires Mathlib and batch
\texttt{B0177}, and the project \texttt{papers/P0062/lean-forms} requires Mathlib and batch
\texttt{B0179}.

\input{leanmap}

\end{document}